\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage[capitalise]{cleveref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\SNR}{\mathsf{SNR}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\sB}{\mathsf{B}}
\newcommand{\sG}{\mathsf{G}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}

\title{The High-Power Capacity of the Discrete-Time\\ Dispersive Optical Fiber Channel}
\author{Mohamed Akrout}
\date{3 January 2027}

\begin{document}
\maketitle

\begin{abstract}
The capacity of an optical fiber with dispersion, Kerr nonlinearity and distributed noise is a long-standing open problem. We consider the standard model with discrete time and continuous distance. For a single mode without loss, the best known bounds at high power differ by a factor of two: the capacity per time sample is at most $\log_2(1+\SNR)$ and at least $\tfrac12\log_2(1+\SNR)-\tfrac12+o(1)$ bits. We close this gap. For a lossless fiber with $N$ strongly coupled modes, any dispersion and any fixed block length, the capacity is $(N-\tfrac12)\log\SNR+c_N+o(1)$ nats as the power grows. The constant $c_N$ is explicit, and it is the same as without dispersion. For a single mode the capacity is $\tfrac12\log_2\SNR-\tfrac12+o(1)$ bits, so the known lower bound is tight up to $o(1)$. In a lossless fiber dispersion therefore costs nothing in the limit of high power, and the Kerr effect costs exactly half a logarithm of slope per time sample, however many modes share that sample. Loss does not change the slope. For a single mode, or if the loss averaged over frequency is the same for all modes, the constant stays explicit and depends on the loss only through this average. For chromatic dispersion, without loss or with a loss that does not depend on frequency, the capacity is $(N-\tfrac12)\log\SNR$ up to an error that is bounded uniformly in the block length. The main new part is the converse. It rests on one inequality that holds for every input: given the input, the joint entropy of the output amplitudes and phases is bounded below, per sample, by a constant, at any power and even when samples are in resonance. We prove it with an explicit change of variables, which removes the drive of strong samples on weak ones, and an entropy functional from kinetic theory. The continuous-time fiber with a band-limited receiver is not covered, and in our view its behavior at high power is still open.
\end{abstract}

\section{Introduction}\label{sec:intro}

The ultimate rate of an optical fiber is set by three effects acting together along the link: dispersion, the Kerr nonlinearity, and amplifier noise. Half a century after the first fibers, the capacity of this channel is still unknown. Many computed rates and lower bounds rise and then fall with launch power \cite{Mitra2001,Essiambre2010}, which led to the term ``nonlinear Shannon limit'' \cite{Ellis2010}. Those curves describe particular inputs, channel models and receivers, and not the capacity itself \cite{Agrell2014,Secondini2017}. The capacity under a constraint on the average power cannot decrease with the power \cite{Agrell2015}. Whether it saturates or keeps growing is the core of the debate.

\paragraph{Dividing the problem.} ``The capacity of the dispersive fiber'' is not one question. \Cref{tab:map} splits it into pieces. It states what was known about each piece and what this paper adds. The second row refers to a model with a fixed number of distance steps and the last row to continuous time. All other rows refer to the discrete-time model of \cref{sec:model}.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.285\textwidth}>{\raggedright\arraybackslash}p{0.375\textwidth}>{\raggedright\arraybackslash}p{0.265\textwidth}@{}}
\toprule
Piece & Known before & This paper\\
\midrule
Upper bound at every power, no loss or gain & $\cC\le\log_2(1+\SNR)$ \cite{Yousefi2015,Kramer2015} & unchanged\\\addlinespace
High power, fixed number of distance steps (more than $2n$), constant loss & $\cC=\frac1{2n}\log_2P+O(1)$ \cite{Yousefi2016}, as read in \cite{Sefidgaran2021} & unchanged\\\addlinespace
High power, continuous distance, lower bound & $\cC\ge\frac12\log_2(1+\SNR)-\frac12+o(1)$ without loss \cite{Sefidgaran2021} & for chromatic dispersion, without loss or with a loss that does not depend on frequency, an error bounded uniformly in $n$\\\addlinespace
High power, continuous distance, \textbf{upper bound} & open, to our knowledge. Equality if the nonlinearity goes to infinity first \cite{Sefidgaran2021} & slope $\frac12$ and, without loss, the constant $-\frac12$\\\addlinespace
Several strongly coupled modes, with dispersion & open, to our knowledge & slope $N-\frac12$ and, without loss, the constant $c_N$\\\addlinespace
Loss, constant or depending on frequency & lower bound with slope $\frac12$ and an explicit constant \cite{Sefidgaran2021} & matching upper bound with the same constant, also for several modes with equal average loss\\\addlinespace
Capacity formula at a given finite power & open & open\\\addlinespace
Continuous time, band-limited receiver & saturation claimed in \cite{Yousefi2016}, open in our view (\cref{sec:discussion}) & not covered\\
\bottomrule
\end{tabular}
\caption{The problem in pieces. $P$ is the power per time sample, $\SNR$ the signal-to-noise ratio, $n$ the number of time samples in a block and $N$ the number of modes. The earlier results are for one mode, except that \cite[Section~V]{Kramer2015} extends the bound in the first row to several polarizations, cores and modes.}\label{tab:map}
\end{table}

At high power the best previous bounds differ by a factor of two. For one mode the authors of \cite{Sefidgaran2021} prove that the number of complex signal degrees of freedom, that is $\lim_{P\to\infty}n\,\cC(P)/\log P$, is \emph{at least} $n/2$. (They define the capacity as a limit of split-step capacities. By \cref{prop:limit} it is the same as ours.) So it was known that the capacity of this model grows without bound. If the nonlinearity coefficient goes to infinity before the distance step goes to zero, they obtain the law $\frac12\log_2\SNR-\frac12+o(1)$ for a lossless fiber \cite[Theorem~5]{Sefidgaran2021}, and they report that their lower bound appears to be tight in simulations. We show that the number is \emph{exactly} $n/2$ for every fixed fiber with one mode, and that the constant of \cite{Sefidgaran2021} is sharp, both without and with loss.

\paragraph{Why the converse is the hard half.} Without dispersion each sample evolves alone, its output law is explicit \cite{Mecozzi1994,Turitsyn2003,Yousefi2011}, and one sees directly that noise on the amplitude turns into a large phase error. With dispersion the samples exchange energy. When two samples have nearly equal power they are in resonance: their relative phase can lock, and their joint law is no longer close to the dispersion-free one. A converse has to rule out that some input exploits this, or any other configuration of weak and strong samples, to protect its phases. We do this with a single inequality that is uniform in the input (\cref{thm:key}).

\paragraph{Ideas of the proof.}
\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item \emph{Duality} \cite{LapidothMoser2003} turns the capacity into one entropy inequality for a fixed input.
\item A \emph{strong sample driving a weak one} acts at a very high frequency. An explicit shift of the weak sample, by $v_j/(\gamma\abs{v_j}^2)$ per unit of coupling to the strong sample $v_j$, removes this drive exactly.
\item What is left is a kinetic equation. Noise smooths the amplitudes, and the Kerr effect turns amplitude differences into phase differences at a rate proportional to the amplitude. We add weighted derivatives to the entropy, in the spirit of \emph{hypocoercivity} \cite{Villani2009,Herau2007}. The resulting functional shows that the joint entropy of amplitudes and phases is bounded below at any power, resonant or not. The bound adds up over the samples, so it is linear in the block length.
\item For the \emph{lower bound} that holds for all block lengths we use Gaussian inputs. In a lossless fiber they stay Gaussian, so close resonances are rare at every distance.
\item For the \emph{sharp constant} the block length is fixed. We show that for every input with $\norm x^2\le P(\log P)^6$ the energy of every single sample is conserved up to $P^{0.9}$, except with probability $P^{-10}$. Antisymmetry of the exchange cancels all small denominators. With loss that depends on frequency this argument fails. But away from resonances the energies still follow the average loss, and inputs near a resonance still give outputs near a resonance. The converse needs no more than that.
\end{enumerate}

\section{Model and results}\label{sec:model}

A block consists of $n$ time samples. Sample $k$ is a vector $q_k\in\C^N$: $N=1$ for a scalar field, $N=2$ for two polarizations in the Manakov regime, and larger $N$ for strongly coupled spatial modes. The field obeys
\begin{equation}\label{eq:sde}
\dd q_k=\ii\Big(\sum_{j=1}^nA_{kj}q_j+\gamma\abs{q_k}^2q_k\Big)\dd z+\sigma\,\dd W_k,\qquad 0\le z\le L,\qquad q(0)=X,\quad Y=q(L).
\end{equation}
Here $A=(A_{kj})$ is an $nN\times nN$ matrix with blocks $A_{kj}\in\C^{N\times N}$, $\gamma\ne0$, $\sigma>0$, and the entries of $W$ are independent standard complex Brownian motions, $\E\abs{W_{k,a}(z)}^2=z$. If $A$ is Hermitian the linear part is lossless, and it describes dispersion of any order, differential group delay and linear mode coupling. For a split-step simulation on $n$ grid points, $A=F^{-1}\diag(\tfrac{\beta_2}{2}\omega_\ell^2)F$, where $F$ is the discrete Fourier transform, $\omega_\ell$ are the frequencies of the grid and $\beta_2$ is the group-velocity dispersion, and \eqref{eq:sde} is its limit as the distance step goes to zero. A matrix $A$ that is not Hermitian describes loss or gain, which may depend on frequency.

Blocks are used independently. The capacity per time sample is
\begin{equation}\label{eq:cap}
\cC(P)=\sup\Big\{\tfrac1n I(X;Y):\ \E\norm{X}^2\le nP\Big\},\qquad \SNR=\frac{P}{\sigma^2L},
\end{equation}
where $P$ is the power per time sample, summed over the modes, and $\sigma^2L$ is the noise power per sample and mode. Logarithms are natural unless a base is given. In \cite{Sefidgaran2021} the capacity with continuous distance is the limit of the capacities of split-step models when the distance step goes to zero. \Cref{prop:limit} in \cref{app:limit} shows that this limit exists and equals \eqref{eq:cap}, so our results apply to it. We measure the coupling by
\begin{equation}\label{eq:a0}
a_0=\max\Big\{\max_k\sum_j\abs{A_{kj}},\ \max_j\sum_k\abs{A_{kj}}\Big\},
\end{equation}
where $\abs{A_{kj}}$ is the operator norm of the block. By Schur's test, $\norm A\le a_0$. For chromatic dispersion with sample spacing $T_{\mathrm s}$ and even $n$, the entry of $A$ at distance $m\neq0$ from the diagonal is $\beta_2(-1)^m\pi^2/(n^2T_{\mathrm s}^2\sin^2(\pi m/n))$, and the diagonal entry has the sign of $\beta_2$. The signs alternate, so
\begin{equation}\label{eq:a0cd}
a_0=\norm A=\frac{\pi^2\abs{\beta_2}}{2T_{\mathrm s}^2}\qquad\text{for every even }n .
\end{equation}
For odd $n$ the entries carry the additional factor $\cos(\pi m/n)$, and $a_0$ is smaller than \eqref{eq:a0cd} because $\cos x<(\sin x/x)^2$ on $(0,\frac\pi2)$. So $a_0$ stays bounded as the block grows. This is a property of chromatic dispersion and not of every lossless fiber. If the dispersion relation jumps across the edge of the band, as it does for a group-delay difference between modes or for odd-order dispersion on the full periodic grid, the entries of $A$ decay only like $1/\abs m$ and $a_0$ grows like $\log n$.

\begin{theorem}[Exact high-power capacity]\label{thm:main}
Let $n,N,A,\gamma,\sigma,L$ be fixed.
\begin{enumerate}[label=(\alph*),itemsep=1pt]
\item Let $A$ be Hermitian. As $P\to\infty$,
\begin{equation}\label{eq:main}
\cC(P)=\Big(N-\frac12\Big)\log\SNR+c_N+o(1),\qquad c_N=\Big(N-\frac12\Big)\log\frac2{2N-1}+\log\frac{\Gamma(N-\frac12)}{2\sqrt\pi\,\Gamma(N)} .
\end{equation}
For a single mode this is $\cC(P)=\tfrac12\log_2\SNR-\tfrac12+o(1)$ bits per sample.
\item More generally, suppose that there is a real number $\bar\alpha$ with $A_{kk}-A_{kk}^\dagger=\ii\bar\alpha I$ for every $k$. Then the same law holds with $\SNR$ replaced by
\begin{equation}\label{eq:snrloss}
\SNR'=\frac{\bar\alpha L}{\ee^{\bar\alpha L}-1}\,\SNR,\qquad\text{and }\SNR'=\SNR\text{ if }\bar\alpha=0 .
\end{equation}
\end{enumerate}
\end{theorem}

The right-hand side of \eqref{eq:main} does not contain $A$ or $\gamma$. Part (b) is about loss. If the power loss per unit length is $\alpha(\omega)$ at frequency $\omega$, then $A=F^{-1}\diag(\tfrac{\beta_2}2\omega_\ell^2+\tfrac\ii2\alpha(\omega_\ell))F$ for one mode, and $\bar\alpha$ is the average of $\alpha(\omega_\ell)$ over the grid. So for one mode the condition always holds. For several modes it says that the loss, averaged over the grid, is the same for all modes and does not couple them. At a single frequency it may depend on the mode. In the limit only the average loss matters. The number $\SNR'$ is the signal-to-noise ratio at the output of a fiber whose loss is $\bar\alpha$ at every frequency and in every mode: the signal arrives with power $\ee^{-\bar\alpha L}P$, and the noise with power $\sigma^2(1-\ee^{-\bar\alpha L})/\bar\alpha$.

\begin{corollary}\label{cor:disp}
In the setting of \cref{thm:main}(a) or (b), let $\cC_0(P)$ be the capacity of the channel in which the samples are not coupled, that is with $A_{kj}=0$ for $k\neq j$ and the same blocks $A_{kk}$. Then $\cC(P)-\cC_0(P)\to0$ as $P\to\infty$.
\end{corollary}

The law without coupling was known. At high power the common phase of the components of each sample becomes uniform, and \eqref{eq:main} is then the high-power capacity of a channel in which every block of $N$ symbols is rotated by one random phase. This capacity was found by Lapidoth \cite{Lapidoth2002} for $N=1$ and by Durisi \cite[Theorem~1]{Durisi2012} for every $N$, with power and capacity counted per symbol. For the fiber with one mode and no dispersion, the unbounded growth was shown in \cite{Turitsyn2003}. The law is given in \cite[Section~VI]{Yousefi2011}, which combines a lower bound of Mecozzi and Shtaif \cite{Mecozzi2001} with a duality bound of Moser \cite{Moser2004}. (In the signal-to-noise ratio used there the power carries an additional factor $1-\frac2\pi$.) Half-normal amplitude and uniform phase are then asymptotically optimal. \Cref{cor:disp} says that neither dispersion nor the variation of the loss with frequency changes this law.

The linear channel ($\gamma=0$) with Hermitian $A$ has capacity $N\log(1+\SNR/N)$. The Kerr effect thus removes exactly half a logarithm per time sample, not per mode. The surviving fraction of the slope is $1-\frac1{2N}$: $50\%$ for one mode, $75\%$ for two polarizations, $95\%$ for ten strongly coupled modes.

\begin{theorem}[Every block length]\label{thm:robust}
Let $P$ be the power per time sample, summed over the modes, as in \eqref{eq:cap}. There is a constant $c$ that depends only on $N,a_0,\gamma,\sigma,L$, and \emph{not} on $n$, such that
\begin{align}
\cC(P)&\le\Big(N-\frac12\Big)\log(1+P)+c &&\text{for all }P>0\text{ and every matrix }A,\label{eq:ub}\\
\cC(P)&\ge\Big(N-\frac12\Big)\log P-c &&\text{for all }P\ge1\text{, if $A-A^\dagger$ is a multiple of the identity.}\label{eq:lb}
\end{align}
For every other matrix $A$, \eqref{eq:lb} holds with $c\,n$ in place of $c$. The constant $c$ can be chosen non-decreasing in $a_0$.
\end{theorem}

The condition in \eqref{eq:lb} means that the fiber has no loss, or a loss or gain that is the same at all frequencies and in all modes. For chromatic dispersion and such a loss the capacity per sample is thus $(N-\frac12)\log P$ up to an error that is bounded uniformly in the block length. The same holds for every family of such fibers whose $a_0$ stays bounded, and both bounds then also hold for the upper and the lower limit of $\cC(P)$ as $n\to\infty$. Bound \eqref{eq:ub} holds at every power, but $c$ is not explicit. For a lossless fiber it improves on the known bound $N\log(1+\SNR/N)$ \cite{Yousefi2015,Kramer2015} only when $P$ is large. The upper bound includes loss that depends on frequency. With a \emph{fixed} distance step, that case is reported to behave as $\frac1n\log\log P$ \cite{Yousefi2016,Sefidgaran2021}. With continuous distance the growth is logarithmic, with the same slope as without loss. For one mode and a fixed block length this lower bound is already contained in \cite[Theorem~1]{Sefidgaran2021}. The linear operator of that paper includes a loss that may depend on frequency, and its noise is white along the fiber and across the samples. Its explicit constant depends on the loss only through the average over frequency. In our notation it is $\frac12\log_2\SNR'-\frac12$ bits, so \cref{thm:main}(b) shows that it is sharp.

Both converses rest on one inequality. Here $h$ is differential entropy on $\C^{nN}\cong\R^{2nN}$.

\begin{theorem}[Key inequality]\label{thm:key}
There is a constant $c$ that depends only on $N,a_0,\gamma,\sigma,L$ such that for every $n$, every matrix $A$ and every input $x\in\C^{nN}$
\begin{equation}\label{eq:key}
h(Y\,|\,X=x)\ \ge\ \sum_{k=1}^n\E\big[\log(1+\abs{Y_k})\,\big|\,X=x\big]-c\,n .
\end{equation}
\end{theorem}

A linear channel violates \eqref{eq:key}: its conditional entropy does not grow with $\abs{Y_k}$. The gain $\log\abs{Y_k}$ is, up to a constant, the logarithm of the length of the circle over which the phase of sample $k$ spreads.

\paragraph{Notation.} $c,C$ are positive constants that may change from line to line. In \cref{sec:duality,sec:key,sec:lower} and in \cref{app:decay,app:lsi} they depend only on $N,a_0,\gamma,\sigma,L$, never on $n$, on $P$ or on the input. We use $a_0$ only through upper bounds, so these constants can be chosen non-decreasing in $a_0$. We write $\kappa=\sigma^2/4$, and $\langle a,b\rangle=\re(a^\dagger b)$ for the real inner product. Derivatives are real derivatives. Taking complex conjugates in \eqref{eq:sde} changes the sign of $\gamma$ and replaces $A$ by $-\bar A$, so we may assume $\gamma>0$.

\section{Reduction to the key inequality}\label{sec:duality}

For $s\ge1$ let
\begin{equation}\label{eq:gs}
g_s(y)=\frac1{Z_s}\,\frac{\ee^{-\abs y^2/(2s^2)}}{(1+\abs y^2)^{1/2}},\quad y\in\C^N,\qquad
\kappa_N=\int_{\C^N}\frac{\ee^{-\abs y^2/2}}{\abs y}\,\dd y=\frac{\pi^N2^{N-1/2}\Gamma(N-\frac12)}{\Gamma(N)} .
\end{equation}
Then $Z_s\le\kappa_Ns^{2N-1}$, and $Z_s/(\kappa_Ns^{2N-1})\to1$ as $s\to\infty$. Let $G$ be the law on $\C^{nN}$ with density $\prod_kg_s(y_k)$. For every input law, $I(X;Y)\le\E\,D(P_{Y|X}\Vert G)$, and
\begin{equation}\label{eq:dual}
D(P_{Y|X=x}\Vert G)=n\log Z_s+\frac{\E_x\norm Y^2}{2s^2}+\sum_{k}\tfrac12\E_x\log(1+\abs{Y_k}^2)-h(Y|X=x),
\end{equation}
where $\E_x$ is the expectation given $X=x$. Since $\tfrac12\log(1+t^2)\le\log(1+t)$, \cref{thm:key} bounds the last two terms by $cn$:
\begin{equation}\label{eq:dualbound}
D(P_{Y|X=x}\Vert G)\le n\log Z_s+\frac{\E_x\norm Y^2}{2s^2}+c\,n .
\end{equation}

\begin{proof}[Proof of the upper bound \eqref{eq:ub}]
It\^o's formula and Gronwall's inequality give $\E_x\norm Y^2\le C(n+\norm x^2)$. Take $s^2=1+P$ in \eqref{eq:dualbound}, average over $X$ and divide by $n$.
\end{proof}

The rest of the paper proves \cref{thm:key} (\cref{sec:key}), the lower bound \eqref{eq:lb} (\cref{sec:lower}) and the sharp constant (\cref{sec:sharp}).

\section{Proof of the key inequality}\label{sec:key}

Let $\rho\ge1$ be a constant, to be fixed in \cref{lem:shift} in terms of $N,a_0,\gamma$ only, and let $\lambda(y)=(\rho^2+\abs y^2)^{1/2}$ for $y\in\C^N$. We prove \eqref{eq:key} in an equivalent form: the entropy of the law of $Y$ \emph{relative to the measure} $\prod_k\lambda(y_k)^{-1}\dd y_k$ is at most $Cn$. For $N=1$ this measure is close to $\dd r\,\dd\theta$, the area on a cylinder with the amplitude as height and the phase as angle. So the claim is that amplitudes and phases together have bounded relative entropy on this cylinder.

The mechanism is simple. Noise smooths the amplitude. The Kerr effect rotates the phase at a rate that depends on the amplitude, with a slope proportional to the amplitude. This shear spreads the law around the cylinder. The difficulty is the coupling. Its force on a sample can be much larger than the sample itself, and in resonance it does not average out.

\paragraph{Summable matrices.} We call a non-negative $n\times n$ matrix $\sG=(\sG_{kj})$ \emph{summable} if all its row sums and all its column sums are at most $C$. Sums, products and transposes of summable matrices are summable, and $\norm{\sG u}\le C\norm u$ in the Euclidean norm and in the maximum norm. We write $\sG$ for any such matrix, which may change from line to line. The matrix $(\abs{A_{kj}})$ is summable.

\subsection{Removing the drive of strong samples on weaker ones}\label{sec:shift}

A sample $j$ that is much stronger than sample $k$ pushes it with a force of size $\abs{q_j}\gg\abs{q_k}$, but this force rotates at rate about $\gamma\abs{q_j}^2$. Let $\varphi(v)=v/\abs v^2$, and let $\chi:[0,\infty)\to[0,1]$ be smooth with $\chi=0$ on $[0,1]$ and $\chi=1$ on $[4,\infty)$. Define new variables $v=(v_1,\dots,v_n)$ by
\begin{equation}\label{eq:shift}
q_k=\Psi(v)_k=v_k+\xi_k(v),\qquad \xi_k=\frac1\gamma\sum_{j\neq k}\chi_{kj}A_{kj}\,\varphi(v_j),
\end{equation}
where $\lambda_k=\lambda(v_k)$ and $\chi_{kj}=\chi(\abs{v_j}^2/\lambda_k^2)$.
The switch $\chi_{kj}$ keeps only the samples $j$ that are stronger than $k$. Consider the Kerr flow $\dot v_j=\ii\gamma\abs{v_j}^2v_j$, and let $\cK$ be the derivative along it. Rotating $v_j$ by a phase rotates $\varphi(v_j)$ by the same phase and leaves all $\chi_{kj}$ unchanged, so
\begin{equation}\label{eq:exact}
\cK\xi_k=\frac1\gamma\sum_{j\neq k}\chi_{kj}A_{kj}\,\ii\gamma\abs{v_j}^2\varphi(v_j)=\ii\sum_{j\neq k}\chi_{kj}A_{kj}v_j .
\end{equation}
This is exactly the force that the stronger samples exert on sample $k$, so it disappears from the equation for $v_k$. Let $V$ be the drift of \eqref{eq:sde}, let $b=(D\Psi)^{-1}(V\circ\Psi)$ be the same vector field in the variables $v$, and write $b_k=\ii\gamma\abs{v_k}^2v_k+e_k$.

\begin{lemma}\label{lem:shift}
If $\rho$ is large enough, $\Psi$ is a diffeomorphism of $\C^{nN}$, and for all $v$, $k$ and $j$
\begin{enumerate}[label=(\alph*),itemsep=1pt]
\item $\abs{\xi_k}\le C/\lambda_k\le1$, and $\abs{(D\Psi)_{kj}}\le\sG_{kj}$, $\abs{((D\Psi)^{-1})_{kj}}\le\sG_{kj}$;
\item $\abs{e_k}\le C\lambda_k$ and $\abs{D_{v_j}e_k}\le\sG_{kj}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\xi_{kj}=\gamma^{-1}\chi_{kj}A_{kj}\varphi(v_j)$. It vanishes unless $\abs{v_j}\ge\lambda_k$, and then $\lambda_j\le2\abs{v_j}$. Each derivative of $\chi_{kj}$ costs a factor $C/\lambda_j$ or $C/\lambda_k$. So for $i+l\le3$
\begin{equation}\label{eq:pair}
\abs{D^i_{v_k}D^l_{v_j}\xi_{kj}}\le C\abs{A_{kj}}\,\lambda_j^{-1-l}\lambda_k^{-i}\,\mathbf 1\{\abs{v_j}\ge\lambda_k\}.
\end{equation}
Hence $\abs{\xi_k}\le C/\lambda_k$, and $\abs{(D\Psi-I)_{kj}}\le C\rho^{-2}\sG_{kj}$. For $\rho$ large the row sums and column sums of this bound are at most $\frac12$. The bound does not depend on $v$, so $\xi$ is a contraction in the maximum norm and $\Psi$ is bijective. By the inverse function theorem $\Psi$ is a diffeomorphism, and the Neumann series gives (a).

By \eqref{eq:exact}, the relation $D\Psi\,b=V\circ\Psi$ becomes
\begin{equation}\label{eq:ek}
\begin{gathered}
e_k+\sum_mD_{v_m}\xi_k[e_m]=f_k,\\
f_k=\ii\gamma\big(\abs{q_k}^2q_k-\abs{v_k}^2v_k\big)+\ii A_{kk}q_k+\ii\sum_{j\neq k}(1-\chi_{kj})A_{kj}v_j+\ii\sum_{j\ne k}A_{kj}\xi_j .
\end{gathered}
\end{equation}
The first term of $f_k$ is at most $C\lambda_k^2\abs{\xi_k}\le C\lambda_k$, and in the third term $\abs{v_j}\le2\lambda_k$. So $\abs{f_k}\le C\lambda_k$. By \eqref{eq:pair}, $\sum_m\abs{D_{v_m}\xi_k}\lambda_m\le C\rho^{-2}\lambda_k$. For $\rho$ large, \eqref{eq:ek} therefore gives $\max_k\abs{e_k}/\lambda_k\le2\max_k\abs{f_k}/\lambda_k\le C$.

Next, $\abs{D_{v_m}f_k}\le\sG_{km}$. For the first term and $m=j\ne k$ this holds because $\lambda_k^2\abs{D_{v_j}\xi_k}\le C\abs{A_{kj}}\lambda_k^2\lambda_j^{-2}\mathbf 1\{\abs{v_j}\ge\lambda_k\}\le C\abs{A_{kj}}$. For $m=k$ it is at most $C\lambda_k\abs{\xi_k}+C\lambda_k^2\abs{D_{v_k}\xi_k}\le C$. For the other terms it follows from \eqref{eq:pair} and because $D\chi_{kj}$ vanishes unless $\lambda_k\le\abs{v_j}\le2\lambda_k$. Differentiating \eqref{eq:ek},
\[
D_{v_m}e=(D\Psi)^{-1}\big(D_{v_m}f-(D_{v_m}D\Psi)[e]\big),\qquad\sum_l\abs{D_{v_m}D_{v_l}\xi_k}\,\abs{e_l}\le\sG_{km},
\]
where the last bound uses \eqref{eq:pair} and $\abs{e_l}\le C\lambda_l$. This proves (b).
\end{proof}

From now on $\rho$ is fixed.

\subsection{An entropy functional}\label{sec:functional}

\paragraph{Fields.} A smooth map $v_k\mapsto\zeta(v_k)\in\C^N$ defines the vector field $Zf=\langle\zeta,\nabla_{v_k}f\rangle$. We use $\mathsf X_k$ with $\zeta=v_k/\lambda_k$, which changes the amplitude, and $T_k$ with $\zeta=\ii v_k$, which changes the phase. If $N>1$ we also use the fields with $\zeta=\Omega v_k/\lambda_k$, where $\Omega$ runs through a basis of the trace-free skew-Hermitian matrices. Let $\cZ_k$ consist of $\mathsf X_k$ and the fields with the matrices $\Omega$. All fields of $\cZ_k$ commute with $T_k$, because $\zeta(\ee^{\ii\vartheta}v_k)=\ee^{\ii\vartheta}\zeta(v_k)$. All but $\mathsf X_k$ leave $\abs{v_k}$ unchanged. Since $\cK=\gamma\sum_k\abs{v_k}^2T_k$,
\begin{equation}\label{eq:comm}
[\mathsf X_k,\cK]=\omega_kT_k,\quad\omega_k=\frac{2\gamma\abs{v_k}^2}{\lambda_k},\qquad [Z,\cK]=0\ \text{ for all other }Z\in\cZ_k\cup\{T_k\}.
\end{equation}
This is the shear: a derivative in the amplitude turns into a derivative in the phase, at a rate $\omega_k\approx2\gamma\abs{v_k}$.

For a function $f$ of $q$ let $\hat Zf=(Z(f\circ\Psi))\circ\Psi^{-1}$. We regard $\varsigma=\sum_k\log\lambda(v_k)$ as a function of $q=\Psi(v)$.

\paragraph{The law of $q(z)$.} We consider $0<z\le z_0$ with $z_0=\min(1,L,1/(20a_0))$. We call the law of $q(0)$ \emph{nice} if it has a smooth density $p_0$ with $c_1\ee^{-\norm q^2/(2s_0)}\le p_0(q)\le c_2\ee^{-\norm q^2/(2s_0)}$ for some $c_1,c_2,s_0>0$, and if every derivative of $p_0$ is at most a polynomial times $\ee^{-\norm q^2/(2s_0)}$. Let the law of $q(0)$ be nice, and let $p(z,\cdot)$ be the density of $q(z)$. In \cref{app:reg} we show that $p$ is smooth and positive, that it lies between multiples of two centered Gaussian densities whose variances have a ratio below $\frac43$, and that its derivatives are at most polynomials times the larger one. So all integrals below converge absolutely, derivatives in $z$ may be taken under the integral, and integrations by parts have no boundary terms. None of our bounds depends on the initial density. Let $g=\log p+\varsigma$. This is the log-density of $q(z)$ with respect to $\ee^{-\varsigma}\dd q$, and $\E g$ is the relative entropy. Here and below, $\E f=\E f(q(z))$ for a function $f$ of $z$ and $q$.

For a small constant $\epsilon>0$ let $\tau_k=\lambda_kz/(1+\lambda_kz)\in(0,1)$ and
\begin{equation}\label{eq:weights}
\alpha_k=\frac{\mathsf a\tau_k}{\lambda_k},\qquad\beta_k=\frac{\mathsf b\tau_k^2}{\lambda_k},\qquad\delta_k=\frac{\mathsf d\tau_k^3}{\lambda_k},\qquad(\mathsf a,\mathsf b,\mathsf d)=(\epsilon^3,\epsilon^5,\epsilon^6).
\end{equation}
Our functional is
\begin{equation}\label{eq:Phi}
\Phi(z)=\E g+\cQ,\qquad \cQ=\sum_{k=1}^n\E\Big[\alpha_k\sum_{Z\in\cZ_k}\abs{\hat Zg}^2+2\beta_k\,\hat{\mathsf X}_kg\;\hat T_kg+\delta_k\abs{\hat T_kg}^2\Big].
\end{equation}
Since $\beta_k^2=\epsilon\,\alpha_k\delta_k$, $\cQ$ lies between $\frac12$ and $2$ times the same sum without the mixed terms. Let
\begin{equation}
\cI=\E\norm{\nabla_qg}^2,\qquad\cT=\sum_k\E\,\tau_k^2\abs{\hat T_kg}^2 .
\end{equation}

\begin{proposition}\label{prop:decay}
Let the law of $q(0)$ be nice. There is $c>0$ such that for every small enough $\epsilon$
\begin{equation}\label{eq:decay}
\Phi'(z)\le-c\,(\cI+\mathsf b\,\cT)+C_\epsilon\,n,\qquad0<z\le z_0,
\end{equation}
where only the constant $C_\epsilon$ depends on $\epsilon$.
\end{proposition}

\begin{lemma}[Logarithmic Sobolev inequality]\label{lem:lsi}
Let the law of $q(0)$ be nice. For $0<z\le z_0$ and $0<t\le1$
\begin{equation}\label{eq:lsi}
\E g\le t\,(\cI+\cT)+C\,n\log\frac C{tz}.
\end{equation}
\end{lemma}

The proofs are in \cref{app:decay,app:lsi}. The entropy alone dissipates only $\cI$, the derivatives in the directions of the noise, and for a strong sample this controls the phase poorly: $\abs{\hat T_kg}$ can be as large as $\lambda_k\abs{\nabla g}$. The term $2\beta_k\hat{\mathsf X}_kg\hat T_kg$ repairs this. By \eqref{eq:comm} its derivative contains $-2\beta_k\omega_k\abs{\hat T_kg}^2\approx-4\gamma\mathsf b\tau_k^2\abs{\hat T_kg}^2$, which is the dissipation $\mathsf b\,\cT$. The weights are chosen so that every other term is absorbed.

\begin{proposition}[Entropy bound]\label{prop:bound}
Fix $\epsilon$ small enough. For every law of $q(0)$ with finite second moment, nice or not, and $0<z\le z_0$, $\Phi(z)\le C\,n\log(C/z)$. In particular
\begin{equation}\label{eq:entropybound}
\E g\le C\,n\log\frac Cz,\qquad \sum_k\E\,\lambda_k^{-1}\Big(\sum_{Z\in\cZ_k}\abs{\hat Zg}^2+\abs{\hat T_kg}^2\Big)\le C_z\big(n+\max(-\E g,0)\big),
\end{equation}
where $C_z$ depends also on $z$.
\end{proposition}
\begin{proof}
First let the law of $q(0)$ be nice. Since $\tau_k/\lambda_k\le z$, we have $\alpha_k\le\mathsf az$ and $\delta_k\le\mathsf dz\tau_k^2$, so $\cQ\le Cz(\mathsf a\,\cI+\mathsf d\,\cT)$. Add \eqref{eq:lsi} with $t=\mathsf dz$. As $\mathsf a\le\epsilon$ and $\mathsf d=\epsilon\mathsf b$,
\[
\Phi(z)\le C\epsilon z\,(\cI+\mathsf b\,\cT)+C_\epsilon n\log\frac{C_\epsilon}z .
\]
With \eqref{eq:decay} this gives $\Phi'\le-\frac Kz\big(\Phi-C_\epsilon n\log\frac{C_\epsilon}z\big)+C_\epsilon n$, where $K=c/(C\epsilon)\ge1$ for small $\epsilon$. For nice initial laws $\Phi$ stays bounded as $z\to0$. So we can multiply by $z^K$ and integrate from $0$:
\[
z^K\Phi(z)\le C_\epsilon n\int_0^z\Big(Ky^{K-1}\log\frac{C_\epsilon}y+y^K\Big)\dd y\le 3\,C_\epsilon n\,z^K\log\frac{C_\epsilon}z .
\]
By \cref{app:reg} every initial law with finite second moment is a limit of nice laws along which $\Phi(z)$ can only drop in the limit. So the bound holds for every such law. The first part of \eqref{eq:entropybound} follows from $\cQ\ge0$. For the second part, $\cQ=\Phi-\E g$, and for fixed $z$ both $\alpha_k$ and $\delta_k$ are at least $c_z/\lambda_k$.
\end{proof}

\subsection{Conclusion}

\begin{proof}[Proof of \cref{thm:key}]
Apply \cref{prop:bound} with $z=z_0$ to the process on the last segment $[L-z_0,L]$, started from the law of $q(L-z_0)$ given $X=x$. Since $\E g=-h(Y|X=x)+\E_x\varsigma(Y)$,
\[
h(Y|X=x)\ge\sum_k\E_x\log\lambda(v_k)-C\,n,\qquad v=\Psi^{-1}(Y) .
\]
By \cref{lem:shift}(a), $\abs{Y_k-v_k}\le1$. So $\lambda(v_k)\ge\frac14(1+\abs{Y_k})$, and \eqref{eq:key} follows.
\end{proof}

\section{The lower bound}\label{sec:lower}

Write $E_k=\abs{q_k}^2$, $U_k(z)=\ee^{-\ii A_{kk}z}$, $\Theta_k(z)=\gamma\int_0^zE_k$, and $\tilde q_k=\ee^{-\ii\Theta_k}U_kq_k$. Since $\ee^{-\ii\Theta_k}$ is a scalar,
\begin{equation}\label{eq:rot}
\dd\tilde q_k=\ii\sum_{j\neq k}f_{kj}\,\dd z+\sigma\,\ee^{-\ii\Theta_k}U_k\,\dd W_k,\qquad f_{kj}=\ee^{-\ii\Theta_k}U_kA_{kj}q_j .
\end{equation}

\begin{lemma}\label{lem:gauss}
Let $P\ge1$, and let $X$ have independent, circularly symmetric complex Gaussian components of variance $P/N$. There is a constant $c$ that depends only on $N,a_0,\gamma,\sigma,L$ such that $\E\abs{\tilde q_k(L)-X_k}\le c$ for all $k$ if $A$ is Hermitian, and $\E\abs{\tilde q_k(L)-X_k}\le\ee^{c\,n}$ for all $k$ and every $A$.
\end{lemma}
\begin{proof}
\emph{The law along the fiber.} The Gaussian law of $X$ is nice. So by \cref{app:reg} the density of $q(z)$, $0\le z\le L$, is a bounded classical solution of the Fokker--Planck equation. If $A$ is Hermitian, $V$ is divergence-free and orthogonal to $q$. Then the Gaussian density with variance $P_z=P/N+\sigma^2z$ per component, which depends only on $\norm q$, is also such a solution. \Cref{lem:compare}, applied to the difference of the two with both signs, shows that they agree, so the components of $q(z)$ remain independent Gaussians. If $A$ is not Hermitian, $\langle q,V\rangle\le a_0\norm q^2$ and $\abs{\divg V}\le2Na_0n$. Then $\ee^{4a_0nNz}(\pi P_z)^{-nN}\ee^{-\norm q^2/P_z}$, with $P_z'=\sigma^2+2a_0P_z$ and $P_0=P/N$, is a supersolution of the Fokker--Planck equation. By \cref{lem:compare} the density of $q(z)$ is at most $\ee^{4a_0nNL}$ times a Gaussian density, with $P/N\le P_z\le CP$. In both cases
\begin{equation}\label{eq:compare}
\E f(q(z))\le\bar c\,\E f(\mathsf q)\quad\text{for }f\ge0,
\end{equation}
where $\mathsf q$ has independent Gaussian components of variance $P_z$, with $\bar c=1$ in the Hermitian case and $\bar c=\ee^{4a_0nNL}$ otherwise. For $\mathsf q$ the density of $\abs{\mathsf q_j}^2-\abs{\mathsf q_k}^2$, also when weighted with a polynomial of degree $m$ in the moduli of the samples, is at most $C_mP^{m/2-1}$. So for $f\ge0$ and $m\ge0$
\begin{equation}\label{eq:rare}
\E\big[(\abs{\mathsf q_j}+\abs{\mathsf q_k}+\abs{\mathsf q_l})^m\,f\big(\abs{\mathsf q_j}^2-\abs{\mathsf q_k}^2\big)\big]\le C_mP^{m/2-1}\int_\R f(t)\,\dd t .
\end{equation}
Close resonances are therefore rare.

\emph{One pair.} Fix $j\ne k$, and let $\omega=\gamma(E_j-E_k)$ and $\mathsf r(\omega)=\omega/(\omega^2+\gamma^2P)$. Then $\dd f_{kj}=(\ii\omega f_{kj}+\mathsf u_{kj})\,\dd z+\dd\mathsf m_{kj}$, where $\abs{\mathsf u_{kj}}\le C\abs{A_{kj}}(\abs{q_j}+\sum_l\abs{A_{jl}}\abs{q_l})$, and $\mathsf m_{kj}$ has quadratic variation at most $C\abs{A_{kj}}^2$ per unit length. Since $1=\omega\mathsf r(\omega)+\gamma^2P/(\omega^2+\gamma^2P)$,
\begin{equation}\label{eq:split}
\int_0^Lf_{kj}\,\dd z=-\ii\int_0^L\mathsf r(\omega)\big(\dd f_{kj}-\mathsf u_{kj}\,\dd z-\dd\mathsf m_{kj}\big)+\int_0^L\frac{\gamma^2P}{\omega^2+\gamma^2P}\,f_{kj}\,\dd z .
\end{equation}
In the first integral we integrate by parts, which moves the differential to $\mathsf r(\omega)$. Let $\Lambda=\abs\omega+\gamma\sqrt P$. Then $\abs{\mathsf r^{(i)}(\omega)}\le C\Lambda^{-1-i}$ for $i\le2$. The drift of $\omega$ is at most $C(1+\abs{q_j}\sum_l\abs{A_{jl}}\abs{q_l}+\abs{q_k}\sum_l\abs{A_{kl}}\abs{q_l})$, and its quadratic variation is at most $C(E_j+E_k)$ per unit length. By \eqref{eq:compare} and \eqref{eq:rare}, the expected size of each term, divided by $\bar c\abs{A_{kj}}$, is as follows.
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item The boundary terms and the term with $\mathsf u_{kj}$ are of the form $\abs q\Lambda^{-1}$. By the Cauchy--Schwarz inequality their expectation is at most $C\big(P\cdot P^{-1}P^{-1/2}\big)^{1/2}=CP^{-1/4}$.
\item The martingale terms have second moments at most $C\,\E\Lambda^{-2}\le CP^{-3/2}$ and $C\,\E\abs q^4\Lambda^{-4}\le CP^{-1/2}$.
\item The drift of $\omega$ gives $C\,\E\abs q^3\Lambda^{-2}\le CP^{3/2-1-1/2}=C$.
\item The second-order It\^o terms give $C\,\E\abs q^3\Lambda^{-3}+C\,\E\abs q\Lambda^{-2}\le CP^{-1/2}$.
\item The last integral in \eqref{eq:split} gives $C\,\E\,P\abs q\Lambda^{-2}\le CP^{1+1/2-1-1/2}=C$.
\end{itemize}
The constants do not depend on $n$, because the sums over $l$ cost only a factor $a_0$. So $\E\abs{\int_0^Lf_{kj}\,\dd z}\le C\bar c\abs{A_{kj}}$. Sum over $j$, which costs another factor $a_0$, and note that the noise term in \eqref{eq:rot} has bounded second moment.
\end{proof}

\begin{proof}[Proof of the lower bound \eqref{eq:lb}]
Let $X$ be as in \cref{lem:gauss}. Given $X$, $Y_k=\ee^{\ii\Theta_k(L)}U_k(L)^{-1}\tilde q_k(L)$ is at distance at most $C\abs{\tilde q_k(L)-X_k}$ from the circle $\Gamma_k=\{\ee^{\ii\vartheta}U_k(L)^{-1}X_k:\vartheta\in\R\}$. The set of points at distance at most $t$ from $\Gamma_k$ has volume at most $C(\abs{X_k}t^{2N-1}+t^{2N})$. So the function $c(1+\abs{X_k})^{-1}(1+\dist(y,\Gamma_k))^{-2N-1}$ of $y\in\C^N$ has integral at most one for a suitable $c$. With Jensen's inequality,
\[
h(Y_k|X)\le\E\log(1+\abs{X_k})+(2N+1)\,\E\log\big(1+\dist(Y_k,\Gamma_k)\big)+C\le\tfrac12\log P+c ,
\]
with $c\,n$ in place of $c$ if $A$ is not Hermitian. Now fix the noise path. For each input the solution exists up to $z=L$ with probability one. So for almost every path it exists for almost every input. On this open set of inputs the map $X\mapsto Y$ is smooth and injective, and its Jacobian determinant is the constant $\exp(L\divg V)$. Hence $h(Y)\ge h(Y|W)\ge h(X)-Cn\ge nN\log P-Cn$, and
\[
I(X;Y)\ge h(Y)-\sum_kh(Y_k|X)\ge n\Big(N-\frac12\Big)\log P-c\,n ,
\]
again with $c\,n^2$ in place of $c\,n$ if $A$ is not Hermitian.
\end{proof}

\paragraph{Loss that does not depend on frequency.} Let $A-A^\dagger=\ii\bar\alpha I$ with a real number $\bar\alpha$. Then $\abs{\bar\alpha}\le2a_0$. The field $\hat q(z)=\ee^{\bar\alpha z/2}q(z)$ solves \eqref{eq:sde} with the Hermitian matrix $A-\frac{\ii\bar\alpha}2I$ in place of $A$ and with $\gamma_z=\gamma\ee^{-\bar\alpha z}$ and $\sigma_z=\sigma\ee^{\bar\alpha z/2}$ in place of $\gamma$ and $\sigma$. We repeat the proofs above for $\hat q$. First, the centered Gaussian density with variance $\bar P_z=\ee^{-\bar\alpha z}\big(P/N+\int_0^z\sigma_{z'}^2\,\dd z'\big)$ per component solves the Fokker--Planck equation of $q$. Indeed the drift of $q$ is $-\frac{\bar\alpha}2q$ plus a part that is divergence-free and orthogonal to $q$, and $\bar P_z'=\sigma^2-\bar\alpha\bar P_z$. So \cref{lem:compare} shows as before that the components of $q(z)$, and hence those of $\hat q(z)$, are independent Gaussians, and $\bar c=1$. In \eqref{eq:split} we now have $\omega=\gamma_z(E_j-E_k)$ with $E_k=\abs{\hat q_k}^2$. Its drift contains the new term $-\bar\alpha\,\omega$, which contributes at most $C\,\E\abs{\hat q}\Lambda^{-1}\le CP^{-1/4}$. Given the noise path, the Jacobian determinant of $X\mapsto Y$ is $\ee^{-nN\bar\alpha L}$. So \eqref{eq:lb} holds with a constant that does not depend on $n$.

With the upper bound \eqref{eq:ub} this proves \cref{thm:robust}. It also shows that, for a fiber of this kind, independent Gaussian samples achieve the capacity up to a term that is bounded in $P$.

\section{The sharp constant}\label{sec:sharp}

In this section $n$ is fixed, and $A$ is Hermitian except in \cref{sec:loss}. Constants may depend on everything except $P$ and the input. Put $a=(\log P)^{-3}$ and let $P$ be large.

\subsection{The energy of each sample is almost conserved}

Dispersion can move energy between samples. The next lemma shows that at high power it hardly does so, for \emph{every} input with $\norm x^2\le P(\log P)^6$, resonant or not.

\begin{lemma}\label{lem:energy}
If $\norm x^2\le P/a^2$ and $P\ge P_0$, then
\[
\PP\Big(\max_k\sup_{0\le z\le L}\big|E_k(z)-\abs{x_k}^2\big|>P^{0.9}\,\Big|\,X=x\Big)\le P^{-10}.
\]
\end{lemma}
\begin{proof}
Let $s_{kj}=q_k^\dagger A_{kj}q_j$ and $J_{kj}=-2\im s_{kj}$. Then $J_{jk}=-J_{kj}$ because $A$ is Hermitian, and
\[
\dd E_k=\Big(\sum_{j\neq k}J_{kj}+N\sigma^2\Big)\dd z+2\sigma\langle q_k,\dd W_k\rangle,\qquad
\dd\re s_{kj}=-\gamma(E_j-E_k)\im s_{kj}\,\dd z+\dd\mathsf e_{kj},
\]
where, as long as $\norm q^2\le Q:=P(\log P)^7$, $\mathsf e_{kj}$ has drift at most $CQ$ and quadratic variation at most $CQ$ per unit length. Let $\Xi=P^{0.8}$ and let $\mathsf w$ be smooth with $\abs{\mathsf w^{(i)}}\le C\Xi^{1-i}$ for $i=1,\dots,4$. In $\sum_k\mathsf w(E_k)$ the exchange between $k<j$ contributes $(\mathsf w'(E_k)-\mathsf w'(E_j))J_{kj}\,\dd z$. With the divided difference $\varrho_{kj}=\frac{\mathsf w'(E_j)-\mathsf w'(E_k)}{E_j-E_k}$ this equals
\begin{equation}\label{eq:nosmall}
2\varrho_{kj}(E_j-E_k)\im s_{kj}\,\dd z=\frac2\gamma\varrho_{kj}\big(\dd\mathsf e_{kj}-\dd\re s_{kj}\big).
\end{equation}
\emph{There is no small denominator}: $\varrho_{kj}$ is a smooth function of the energies, with $\abs{\varrho_{kj}}\le C/\Xi$ and $i$-th derivatives at most $C\Xi^{-1-i}$, also where $E_j=E_k$. Integrate \eqref{eq:nosmall} by parts. The boundary terms are at most $CQ/\Xi$. The drift terms are at most $C(Q/\Xi+Q^2/\Xi^2)$. The martingales have quadratic variation at most $C(Q^3/\Xi^4+Q/\Xi^2)$. The remaining terms in $\sum_k\mathsf w(E_k)$ are at most $C(1+Q/\Xi)$, plus a martingale with quadratic variation at most $CQ$. Hence $\sum_k\mathsf w(E_k)$ changes by at most $P^{0.6}$ on $[0,L]$, except with probability at most $P^{-30}$. The condition $\norm q^2\le Q$ fails with smaller probability. Indeed $\dd\norm q^2=nN\sigma^2\,\dd z+2\sigma\sum_k\langle q_k,\dd W_k\rangle$, so $\norm q$ has the law of $\norm{x+\sigma W}$, while $\norm x\le P^{1/2}(\log P)^3$.

Take $\mathsf w(E)=\Xi\,\mathsf w_0((E-u)/\Xi)$ with $\mathsf w_0$ smooth and $\mathsf w_0(t)=\max(t,0)$ for $\abs t\ge1$, for all $u$ in a grid of spacing $\Xi$ in $[-\Xi,2Q]$. We get
\[
\sup_{z\le L,\ u\in\R}\Big|\sum_k(E_k(z)-u)_+-\sum_k(E_k(0)-u)_+\Big|\le C\Xi
\]
with probability at least $1-P^{-20}$, because the grid has at most $P$ points, both sums are $n$-Lipschitz in $u$, and for $u$ outside the grid the difference no longer depends on $u$. The sum of the $m$ largest energies equals $\min_u\{mu+\sum_k(E_k-u)_+\}$. So each \emph{ordered} energy moves by at most $2C\Xi$. At all times every $E_k(z)$ then lies in the union of the intervals of half-length $2C\Xi$ around the initial energies. By continuity $E_k(z)$ stays in the component of this union that contains $E_k(0)$, whose length is at most $4nC\Xi<P^{0.9}$.
\end{proof}

\subsection{For typical inputs dispersion disappears}

The next lemma quantifies how fast oscillations average out.

\begin{lemma}[Oscillating integrals]\label{lem:osc}
Let $f$ be a polynomial of degree $d$ in $(q,\bar q)$, possibly multiplied by phases $\ee^{\pm\ii\Theta_k}$, with coefficients that are bounded together with their $z$-derivatives. Suppose that all its monomials rotate at the same rate: $\dd f=(\ii\omega f+\mathsf u)\dd z+\dd\mathsf m$ with $\omega=\gamma\ell(E)$, $\ell$ a linear form, where $\mathsf u$ is a sum of such terms of degree at most $d$. Let $\mathsf R(E)$ be a product of reciprocals of such linear forms, homogeneous of degree $-\nu$. Let $Q\ge1$ and $0<\epsilon\le1$, and stop all processes when $\norm q^2>Q$ or when one of the linear forms involved falls below $\epsilon Q$ in absolute value. Then every moment of $\sup_z\big|\int_0^z\mathsf R(E)f\,\dd z'\big|$ is at most the corresponding power of $C\epsilon^{-C}Q^{d/2-\nu-1}$, where $C$ depends on the order of the moment.
\end{lemma}
\begin{proof}
Integrate by parts:
\[
\int_0^z\mathsf R f\,\dd z'=\Big[\frac{\mathsf R f}{\ii\omega}\Big]_0^z-\int_0^z\frac{\mathsf R}{\ii\omega}(\mathsf u\,\dd z'+\dd\mathsf m)-\int_0^zf\,\dd\Big(\frac{\mathsf R}{\ii\omega}\Big)-\Big\langle f,\frac{\mathsf R}{\ii\omega}\Big\rangle_z .
\]
Here $\abs f,\abs{\mathsf u}\le CQ^{d/2}$ and $\mathsf m$ has quadratic variation at most $CQ^{d-1}$ per unit length. Each $E_k$ has drift at most $CQ$ and quadratic variation at most $CQ$ per unit length, and each derivative of $\mathsf R/\omega$ in $E$ costs a factor $(\epsilon Q)^{-1}$. Every term is then at most $C\epsilon^{-C}Q^{d/2-\nu-1}$.
\end{proof}

Let $\mathfrak L$ be the finite family of linear forms $E_k$, $E_j-E_k$ and $E_j+E_l-2E_k$ with distinct indices, let $E(x)=(\abs{x_1}^2,\dots,\abs{x_n}^2)$, and define the typical set
\begin{equation}
\cB_P=\big\{x:\ \norm x^2\le P/a^2,\ \ \abs{\ell(E(x))}\ge a^2P\ \text{ for all }\ell\in\mathfrak L\big\}.
\end{equation}
Let
\begin{equation}\label{eq:eta}
\bar\eta=\log(2\pi)+\tfrac{2N-1}2\log(\pi\ee\sigma^2L).
\end{equation}

\begin{lemma}\label{lem:bulk}
As $P\to\infty$, $\displaystyle\sup_{x\in\cB_P}\Big|h(Y|X=x)-\sum_k\log\abs{x_k}-n\bar\eta\Big|\to0$.
\end{lemma}
\begin{proof}
\emph{Step 1: a coupling.} Since $U_k$ is unitary, \eqref{eq:rot} reads $\dd\tilde q_k=\ii\sum_{j\ne k}f_{kj}\,\dd z+\sigma\,\dd\tilde W_k$ with independent Brownian motions $\tilde W_k$. By \cref{lem:energy}, $\abs{\ell(E(q(z)))}\ge\frac12a^2P$ for all $z\le L$ and $\ell\in\mathfrak L$, except with probability $P^{-10}$. Below, $\tilde O(P^{-\mu})$ denotes a process for which, outside that event, every moment of the supremum over $z$ is at most the corresponding power of $CP^{-\mu}(\log P)^C$, where $C$ depends on the order of the moment. \Cref{lem:osc} with $d=1$, $\nu=0$, $Q=P(\log P)^7$ and $\epsilon=\frac12(\log P)^{-13}$ gives
\begin{equation}\label{eq:disp}
\tilde q_k(z)=x_k+\sigma\tilde W_k(z)+\tilde O(P^{-1/2}).
\end{equation}
On the exceptional event we use the Cauchy--Schwarz inequality and $\E_x\norm Y^4\le CP^2/a^4$. It changes the expectations below by $o(1)$ only.
Next, $E_k(z)=\abs{x_k}^2+N\sigma^2z+2\sigma\int_0^z\langle\tilde q_k,\dd\tilde W_k\rangle+\sum_{j\ne k}\int_0^zJ_{kj}$, with $s_{kj}$ and $J_{kj}$ as in the proof of \cref{lem:energy}. Let $\omega=\gamma(E_j-E_k)$. Since $\dd s_{kj}=(\ii\omega s_{kj}+\mathsf u)\dd z+\dd\mathsf m$ with $\mathsf u=\ii(q_k^\dagger A_{kj}(Aq)_j-(Aq)_k^\dagger A_{kj}q_j)$,
\[
\int_0^zJ_{kj}=2\re\!\int_0^z\!\ii s_{kj}=2\re\Big[\frac{s_{kj}}\omega\Big]_0^z-2\re\!\int_0^z\frac{\mathsf u}\omega-2\re\!\int_0^z\!s_{kj}\,\dd\frac1\omega+\tilde O(P^{-1/2}).
\]
In $\mathsf u$ the terms that do not oscillate are $\ii\abs{A_{jk}q_k}^2$ and $-\ii\abs{A_{kj}q_j}^2$, whose real parts vanish. In $\re(s_{kj})\,\dd\omega^{-1}$ the martingale part is $\tilde O(P^{-1/2})$ and the second-order It\^o term $\tilde O(P^{-1})$. The drift contains products $\re(s_{kj})\im(s_{jl})$ and $\re(s_{kj})\im(s_{kl})$. Each is a sum of imaginary parts of monomials. Those that do not oscillate are $\im\abs{s_{kj}}^2=0$, and the others have frequencies $\gamma\ell(E)$ or $2\gamma\ell(E)$ with $\pm\ell\in\mathfrak L$. By \cref{lem:osc} all these integrals are $\tilde O(P^{-1})$. Hence
\[
\sum_{j\ne k}\int_0^zJ_{kj}=\Upsilon_k(z)-\Upsilon_k(0)+\tilde O(P^{-1/2}),\qquad \Upsilon_k=\sum_{j\neq k}\frac{2\re s_{kj}}{\gamma(E_j-E_k)},\qquad\int_0^L\Upsilon_k\,\dd z=\tilde O(P^{-1}).
\]
Put $\Theta_k^0=\gamma\int_0^L\abs{x_k+\sigma\tilde W_k(z)}^2\dd z$. By It\^o's formula $\abs{x_k+\sigma\tilde W_k(z)}^2=\abs{x_k}^2+N\sigma^2z+2\sigma\int_0^z\langle x_k+\sigma\tilde W_k,\dd\tilde W_k\rangle$, which differs from the first three terms of $E_k(z)$ by $\tilde O(P^{-1/2})$, by \eqref{eq:disp}. Integrating $E_k$ over $z$ gives
\begin{equation}\label{eq:phase}
\Theta_k(L)=\Theta_k^0-\gamma L\,\Upsilon_k(0)+\tilde O(P^{-1/2}),
\end{equation}
where $\Upsilon_k(0)$ depends only on $x$. So the phases are those of the dispersion-free channel, up to fixed rotations and a vanishing error.

\emph{Step 2: the phases become uniform.} Let $\bar x_k=U_k(L)^{-1}x_k$ and $\bar Y_k=\ee^{\ii\vartheta_k}(\bar x_k+\mathsf n_k)$, where the $\vartheta_k$ are uniform on $[0,2\pi)$, the $\mathsf n_k\in\C^N$ are complex Gaussian with covariance $\sigma^2L\,I$, and all are independent. Expand
\[
\tilde W_k(z)=\tfrac zL\tilde W_k(L)+\sum_{i\ge1}\mathsf z_i\sin(i\pi z/L),
\]
with independent complex Gaussian vectors $\mathsf z_i$ that are also independent of $\tilde W_k(L)$. The sines are orthogonal on $[0,L]$. So, given $\tilde W_k(L)$, $\Theta_k^0$ is a constant plus the sum over $i$ of $\frac12\gamma\sigma^2L\abs{\mathsf z_i}^2+\langle\mathsf h_i,\mathsf z_i\rangle$, where $\mathsf h_i=2\gamma\sigma\int_0^L\sin(i\pi z/L)\big(x_k+\sigma\frac zL\tilde W_k(L)\big)\dd z$. For real numbers $\kappa_0$ and $\mathsf h$ and a real Gaussian $\mathsf z$ of variance $\mathsf v$,
\[
\big|\E\,\ee^{\ii m(\kappa_0\mathsf z^2+\mathsf h\mathsf z)}\big|=(1+4m^2\kappa_0^2\mathsf v^2)^{-1/4}\exp\Big(-\frac{m^2\mathsf h^2\mathsf v}{2(1+4m^2\kappa_0^2\mathsf v^2)}\Big).
\]
The factors for $i=1,2,3$ give a decay $C\abs m^{-3}$. For $i=1$ we have $\int_0^L\sin(\pi z/L)\,\dd z=2L/\pi$ and $\int_0^L\frac zL\sin(\pi z/L)\,\dd z=L/\pi$, so
\[
\mathsf h_1=\frac{2\gamma\sigma L}\pi\big(2x_k+\sigma\tilde W_k(L)\big),\qquad \abs{\mathsf h_1}\ge\frac{2\gamma\sigma L}\pi\abs{x_k}\quad\text{if }\sigma\abs{\tilde W_k(L)}\le\abs{x_k} .
\]
The condition fails with probability at most $C\ee^{-c\abs{x_k}^2}$. If it holds, the exponential for $i=1$ is at most $\ee^{-c\abs{x_k}^2}$ for every integer $m\ne0$, because $m^2/(1+4m^2\kappa_0^2\mathsf v^2)$ increases with $\abs m$. Summing over $m$, the conditional density of $\Theta_k^0\bmod2\pi$ is $\frac1{2\pi}+O(\ee^{-c\abs{x_k}^2})$. So, up to an error $C\ee^{-ca^2P}$ in total variation, $\ee^{\ii\Theta_k^0}U_k(L)^{-1}(x_k+\sigma\tilde W_k(L))$, $k\le n$, has the law of $\bar Y$, which is invariant under fixed rotations of the phases.

For each $k$ let $\iota(k)$ be a component with $\abs{\bar x_{k,\iota(k)}}\ge\abs{x_k}/\sqrt N$. Write $y_{k,\iota(k)}=r_k\ee^{\ii\theta_k}$, and let $\ee^{\ii\theta_k}w_k$, $w_k\in\C^{N-1}$, be the other components of $y_k$. We use the coordinates $\mathbf x=(r_k,\theta_k,w_k)_{k\le n}$. In them $\dd y=\prod_kr_k\,\dd\mathbf x$, and $\partial_{\theta_k}$ is the rotation of $y_k$. A rotation of $y_k$ changes $\theta_k$ only, so errors in the phases do not affect $r_k$ and $w_k$. By Step 1, $Y$ given $X=x$ and $\bar Y$ can be coupled so that their coordinates differ by at most $P^{-0.45}$, except with probability $P^{-9}$.

\emph{Step 3: the law of $Y$ is smooth.} Let $\cU$ be the set where $\abs{r_k-\bar r_k}$ and $\abs{w_k-\bar w_k}$ are at most $2\log P$ for all $k$, where $(\bar r_k,\bar w_k)$ are the values at $\bar x_k$. By Steps 1 and 2, $Y$ and $\bar Y$ lie in $\cU$, even with $\log P$ in place of $2\log P$, except with probability $CP^{-9}$. Apply \cref{prop:bound} on the last segment $[L-z_0,L]$ to the law of $q(L-z_0)$ given $X=x$, and let $g$ be the log-density of $Y$ defined in \cref{sec:functional}. Here $-\E_xg=h(Y|X=x)-\E_x\varsigma(Y)$ is bounded above: by \eqref{eq:disp} the mean distance of $Y_k$ from the circle $\{\ee^{\ii\vartheta}\bar x_k\}$ is at most $C$, so $h(Y|X=x)\le\sum_kh(Y_k|X=x)\le\sum_k\log\abs{x_k}+C$ as in \cref{sec:lower}, and $\E_x\log\lambda(v_k)\ge\log\abs{x_k}-C$ by \cref{lem:energy}. So
\begin{equation}\label{eq:fisher}
\sum_k\E_x\,\lambda_k^{-1}\Big(\sum_{Z\in\cZ_k}\abs{\hat Zg}^2+\abs{\hat T_kg}^2\Big)\le C .
\end{equation}
On $\cU$ all $\abs{y_k}$ and $\abs{v_k}$ are at least $caP^{1/2}$. There $\xi$ and its first derivatives are at most $P^{-0.4}$, and the coefficients $\zeta$ of the fields in $\cZ_k$, together with $\ii v_k/\abs{v_k}$, span $\C^N$ uniformly, because the unitary group acts transitively on spheres. Moreover $\hat T_kg$ differs from $\partial_{\theta_k}g$ by at most $P^{-0.4}\sum_j\abs{\nabla_{q_j}g}$, by \eqref{eq:TR} below. So for large $P$ the sum over $k$ of $\abs{\nabla_{q_k}g}^2+\abs{\partial_{\theta_k}g}^2$ is at most $C$ times the bracket in \eqref{eq:fisher}, summed over $k$. Let $f'$ be the density of $Y$ with respect to $\dd\mathbf x$. Then $\log f'=g-\varsigma+\sum_k\log r_k$, where $\varsigma$ and $\log r_k$ have bounded derivatives on $\cU$. Since $\partial_{r_k}$ and $\partial_{w_k}$ move $y_k$ at unit speed,
\begin{equation}\label{eq:fisher2}
\int_\cU\norm{\nabla\log f'}^2f'\,\dd\mathbf x\le C\max_{\cU,k}\lambda_k+C\le CP^{1/2}/a .
\end{equation}
Let $\psi$ be a function of $\mathbf x$ with values in $[0,1]$ that is $1$ if all $\abs{r_k-\bar r_k}$, $\abs{w_k-\bar w_k}$ are at most $\log P$, vanishes outside $\cU$, and has bounded gradient. Let $f_1=\psi^2f'/\int\psi^2f'\,\dd\mathbf x$, and let $f_2$ be the density of the coordinates of $\bar Y$, multiplied by $\psi^2$ and normalized in the same way. These cutoffs change the two laws by at most $CP^{-9}$ in $L^1$. Let $\mathcal F(f)=\int\norm{\nabla f}^2f^{-1}\dd\mathbf x$ be the Fisher information. Then $\mathcal F(f_1)\le CP^{1/2}/a$ by \eqref{eq:fisher2}, and $\mathcal F(f_2)\le C$, because the law of $\bar Y$ does not depend on the angles and is a mixture of Gaussians of variance $\sigma^2L$.

\emph{Step 4: entropies.} Let $H(f)=\int f\log f\,\dd\mathbf x$. Both $f_1$ and $f_2$ vanish near $r_k=0$. We extend them by zero to $r_k\in\R$, and let $\mathsf P_t$ be the heat semigroup in the coordinates $\mathbf x$ at time $t=P^{-0.7}$. Since $\frac{\dd}{\dd t}H(\mathsf P_tf)=-\mathcal F(\mathsf P_tf)$ lies between $-\mathcal F(f)$ and $0$,
\begin{equation}\label{eq:heat}
0\le H(f_1)-H(\mathsf P_tf_1)\le t\,\mathcal F(f_1)\le P^{-0.1},\qquad 0\le H(f_2)-H(\mathsf P_tf_2)\le t\,\mathcal F(f_2)\le Ct
\end{equation}
for large $P$. The laws $f_1$ and $f_2$ can be coupled at distance $P^{-0.45}$ except with probability $CP^{-9}$. So $\epsilon'=\norm{\mathsf P_tf_1-\mathsf P_tf_2}_{L^1}\le CP^{-0.45}t^{-1/2}+CP^{-9}\le CP^{-0.1}$. Both densities $\mathsf P_tf_1$ and $\mathsf P_tf_2$ are at most $Ct^{-nN}$, and their masses at distance more than $C\log P$ from the center $\bar{\mathbf x}=(\bar r_k,\bar w_k)$ decay like Gaussian tails. Here and below $\abs{\mathbf x-\bar{\mathbf x}}$ is the distance in the variables $r_k$ and $w_k$ alone. For $t_1,t_2\ge0$ one has
\[
\abs{t_1\log t_1-t_2\log t_2}\le\abs{t_1-t_2}\Big(1+\log^+\max(t_1,t_2)+\log^+\frac1{\abs{t_1-t_2}}\Big).
\]
With $\mathsf D=\abs{\mathsf P_tf_1-\mathsf P_tf_2}$ and $y\log\frac1y\le yb+\ee^{-b-1}$ for $y\ge0$ and $b=\log\frac1{\epsilon'}+\abs{\mathbf x-\bar{\mathbf x}}$, this gives
\[
\abs{H(\mathsf P_tf_1)-H(\mathsf P_tf_2)}\le C\epsilon'\log P+\epsilon'\log\tfrac1{\epsilon'}+\int\mathsf D\,\abs{\mathbf x-\bar{\mathbf x}}\,\dd\mathbf x+C\epsilon'\longrightarrow0 .
\]
Together with \eqref{eq:heat}, $H(f_1)=H(f_2)+o(1)$, uniformly in $x\in\cB_P$.

Now we return to $h(Y|X=x)$. Let $\mathcal N$ be an event with conditional probability $\psi^2(Y)$ given $Y$. Given $\mathcal N$, $Y$ has the density $f_1$ in the coordinates $\mathbf x$. On $\cU$, $\log r_k=\log\bar r_k+o(1)$, so the entropy of $Y$ given $\mathcal N$ is $-H(f_1)+\sum_k\log\bar r_k+o(1)$. In the same way $h(\bar Y)=-H(f_2)+\sum_k\log\bar r_k+o(1)$. The event $\mathcal N^c$ changes $h(Y|X=x)$ by $o(1)$ only. Indeed its probability $\epsilon''$ is at most $CP^{-9}$, so the average of the two conditional entropies differs from $h(Y|X=x)$ by at most the binary entropy of $\epsilon''$. Given $\mathcal N^c$ the entropy of $Y$ is at most $C\log(P/\epsilon'')$ by its second moment, and at least $-C\log(C/\epsilon'')$, because the density of $Y$ is bounded in $L^2(\dd y)$ by \eqref{eq:nash}. So $h(Y|X=x)=\sum_kh(\bar Y_k)+o(1)$.

Finally, let $y'$ be orthogonal to $\ii\bar x_k$ in $\R^{2N}$ with $\abs{y'}\le\log\abs{x_k}$. By Laplace's method the density of $\bar Y_k$ at $\ee^{\ii\phi}(\bar x_k+y')$ is
\[
\frac1{2\pi}\int_0^{2\pi}\frac{\ee^{-\abs{\ee^{\ii\phi}(\bar x_k+y')-\ee^{\ii\vartheta}\bar x_k}^2/(\sigma^2L)}}{(\pi\sigma^2L)^N}\,\dd\vartheta=\frac{1+o(1)}{2\pi\abs{x_k}}\,\frac{\ee^{-\abs{y'}^2/(\sigma^2L)}}{(\pi\sigma^2L)^{N-1/2}} ,
\]
so $h(\bar Y_k)=\log\abs{x_k}+\log(2\pi)+\frac{2N-1}2\log(\pi\ee\sigma^2L)+o(1)$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:main}(a)}{Theorem 1(a)}}\label{sec:proofa}

\paragraph{Upper bound.} Let $s^2=P/(2N-1)$ and let $G$ be the law in \cref{sec:duality}. Write $\ell(E)=\sum_k\ell_kE_k$ for $\ell\in\mathfrak L$, and fix a $k$ with $\ell_k\neq0$. Let $G_\ell$ have density proportional to $\big(1+(\ell(E(y))/(a^2P))^2\big)^{-1}$ with respect to $G$, with normalizing constant $Z_\ell$. Under $G$ the modulus $\abs{y_k}$ has a density at most $C/s$, and $\{r\ge0:\abs{\ell_kr^2-t_0}\le ta^2P\}$ has length at most $C\sqrt t\,a\sqrt P$ for every $t_0$. So $G(\abs{\ell(E)}\le ta^2P)\le C\sqrt t\,a$, and $Z_\ell=\int_0^\infty G(\abs{\ell(E)}\le ta^2P)\,2t(1+t^2)^{-2}\,\dd t\le Ca$. Let $\varepsilon=1/\log\log P$ and use the output law
\[
G'=(1-\varepsilon)G+\frac\varepsilon{\abs{\mathfrak L}}\sum_{\ell\in\mathfrak L}G_\ell .
\]

\emph{Typical inputs}, $x\in\cB_P$. By \eqref{eq:dual}, \cref{lem:bulk}, and $\frac12\E_x\log(1+\abs{Y_k}^2)=\log\abs{x_k}+o(1)$ (from \cref{lem:energy}),
\begin{equation}\label{eq:typ}
D(P_{Y|X=x}\Vert G')\le\log\tfrac1{1-\varepsilon}+D(P_{Y|X=x}\Vert G)\le n\log Z_s+\frac{\norm x^2}{2s^2}-n\bar\eta+o(1).
\end{equation}

\emph{Near-degenerate inputs}, $\norm x^2\le P/a^2$ and $\abs{\ell(E(x))}<a^2P$ for some $\ell\in\mathfrak L$. By \cref{lem:energy}, $\abs{\ell(E(Y))}\le2a^2P$ except with probability $P^{-10}$. This exceptional event contributes only $o(1)$ to $\E_x\log\big(1+(\ell(E(Y))/(a^2P))^2\big)$, by Jensen's inequality and the second moment of $Y$. So with \eqref{eq:dualbound},
\[
\begin{aligned}
D(P_{Y|X=x}\Vert G')&\le\log\frac{\abs{\mathfrak L}}\varepsilon+\log Z_\ell+C+D(P_{Y|X=x}\Vert G)\\
&\le n\log Z_s+\frac{\norm x^2}{2s^2}-3\log\log P+\log\log\log P+C,
\end{aligned}
\]
which for large $P$ is smaller than the right-hand side of \eqref{eq:typ}.

\emph{Very large inputs}, $\norm x^2>P/a^2$. By \eqref{eq:dualbound}, the right-hand side of \eqref{eq:typ} is exceeded by at most $C$. Such inputs have probability at most $na^2\to0$.

Averaging over $X$ with $\E\norm X^2\le nP$ gives
\[
\cC(P)\le\log(\kappa_Ns^{2N-1})+\frac{2N-1}2-\bar\eta+o(1),
\]
and inserting $\kappa_N$, $s$ and $\bar\eta$ gives \eqref{eq:main}.

\paragraph{Lower bound.} Let $X$ have independent samples with density $\abs x^{-1}\ee^{-\abs x^2/(2s^2)}/(\kappa_Ns^{2N-1})$. Then $\E\abs{X_k}^2=(2N-1)s^2$. As above, $\PP(X\notin\cB_P)\le Ca$. Let $X'$ be $X$ conditioned on $\cB_P$, with $s^2=(1-Ca)P/(2N-1)$ so that the power constraint holds. The density of $X'$ is that of $X$ on $\cB_P$, divided by $\PP(X\in\cB_P)$. So
\[
\begin{aligned}
h(X')-\sum_k\E\log\abs{X_k'}&=n\log(\kappa_Ns^{2N-1})+\frac{\E\norm{X'}^2}{2s^2}+\log\PP(X\in\cB_P)\\
&=n\log(\kappa_Ns^{2N-1})+\frac{n(2N-1)}2+o(1),
\end{aligned}
\]
because $\E\norm{X'}^2=n(2N-1)s^2+O(s^2\sqrt a)$ by the Cauchy--Schwarz inequality. Given the noise path the channel preserves volume, as in \cref{sec:lower}, so $h(Y)\ge h(Y|W)=h(X')$. By \cref{lem:bulk},
\[
I(X';Y)\ge h(X')-\sum_k\E\log\abs{X'_k}-n\bar\eta-o(1),
\]
which equals $n$ times the upper bound up to $o(1)$. This proves \cref{thm:main}(a). The value does not depend on the off-diagonal blocks of $A$, which is \cref{cor:disp}. \qed

\subsection{Proof of \texorpdfstring{\cref{thm:main}(b)}{Theorem 1(b)}}\label{sec:loss}

Now let $A_{kk}-A_{kk}^\dagger=\ii\bar\alpha I$ for every $k$. The off-diagonal blocks of $A$ are arbitrary. We first remove the average loss. Let $\hat q(z)=\ee^{\bar\alpha z/2}q(z)$, $\gamma_z=\gamma\ee^{-\bar\alpha z}$ and $\sigma_z=\sigma\ee^{\bar\alpha z/2}$. Then $\hat q(0)=X$, $Y=\ee^{-\bar\alpha L/2}\hat q(L)$, and
\begin{equation}\label{eq:sdeu}
\dd\hat q_k=\ii\Big(\sum_jA'_{kj}\hat q_j+\gamma_z\abs{\hat q_k}^2\hat q_k\Big)\dd z+\sigma_z\,\dd W_k,\qquad A'=A-\tfrac{\ii\bar\alpha}2I.
\end{equation}
The diagonal blocks of $A'$ are Hermitian, and its off-diagonal blocks are those of $A$. In this subsection $E_k=\abs{\hat q_k}^2$, $s_{kj}=\hat q_k^\dagger A_{kj}\hat q_j$ and $J_{kj}=-2\im s_{kj}$. As before, the drift of $E_k$ is $\sum_{j\ne k}J_{kj}+N\sigma_z^2$, and
\begin{equation}\label{eq:su}
\dd s_{kj}=(\ii\omega s_{kj}+\mathsf u_{kj})\,\dd z+\dd\mathsf m_{kj},\qquad\omega=\gamma_z(E_j-E_k),
\end{equation}
with $\mathsf u_{kj}=\ii\big(\hat q_k^\dagger A_{kj}(A'\hat q)_j-(A'\hat q)_k^\dagger A_{kj}\hat q_j\big)$. But $J_{jk}$ is no longer $-J_{kj}$. Two samples in resonance can lose energy together at a rate that differs from the average, and \cref{lem:energy} fails in general (see \cref{sec:num} for an example). The next lemma is enough for our purpose. It says that the energies behave as before when no two samples are in resonance, and that an input near such a resonance gives an output near such a resonance.

\begin{lemma}\label{lem:lossenergy}
Let $\norm x^2\le P/a^2$ and $P\ge P_0$. Given $X=x$, the following holds except with probability $P^{-10}$.
\begin{enumerate}[label=(\alph*),itemsep=1pt]
\item If $\big|\abs{x_j}^2-\abs{x_k}^2\big|\ge a^2P$ for all $j\ne k$, then $\big|E_k(z)-\abs{x_k}^2\big|\le P^{0.6}$ for all $k$ and all $z\le L$.
\item Otherwise $\abs{E_j(L)-E_k(L)}\le2a^2P$ for at least one pair $j\ne k$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\mathsf{gap}(z)=\min_{j\ne k}\abs{E_j(z)-E_k(z)}$, and $\mathsf{gap}=\infty$ if $n=1$. We claim that, except with probability $P^{-10}$,
\begin{equation}\label{eq:increment}
\max_k\abs{E_k(z_2)-E_k(z_1)}\le P^{0.6}\quad\text{whenever }z_1<z_2\text{ and }\mathsf{gap}\ge\tfrac12a^2P\text{ on }[z_1,z_2].
\end{equation}
By Gronwall's inequality for $(1+\norm{\hat q}^2)^{1/2}$ we have $\norm{\hat q}^2\le Q:=P(\log P)^7$ on $[0,L]$, except with probability $P^{-30}$. Fix $c>0$ such that $\abs{E_j-E_k}\ge\frac12a^2P$ implies $\abs\omega\ge ca^2P$. Let $\mathsf r$ be a smooth function with $\mathsf r(\omega)=1/\omega$ for $\abs\omega\ge ca^2P$ and $\abs{\mathsf r^{(i)}(\omega)}\le C(a^2P+\abs\omega)^{-1-i}$ for $i\le2$. On an interval as in \eqref{eq:increment}, $\ii s_{kj}=\mathsf r(\omega)\,\ii\omega s_{kj}$, so by \eqref{eq:su}
\[
\int_{z_1}^{z_2}\ii s_{kj}\,\dd z=\int_{z_1}^{z_2}\mathsf r(\omega)\big(\dd s_{kj}-\mathsf u_{kj}\,\dd z-\dd\mathsf m_{kj}\big).
\]
After an integration by parts the right-hand side is the increment over $[z_1,z_2]$ of a process that is defined on all of $[0,L]$. The boundary term and the term with $\mathsf u_{kj}$ are at most $CQ/(a^2P)$. The drift of $\omega$ is at most $C(Q+\abs\omega)$ and gives at most $CQ^2/(a^2P)^2$. The martingales have quadratic variation at most $C\big(Q/(a^2P)^2+Q^3/(a^2P)^4\big)$, and the terms with $\mathsf r''$ and with the cross variation are smaller. So the process is at most $(\log P)^C$ on $[0,L]$, except with probability $P^{-30}$. The martingale part of $E_k$ has quadratic variation at most $CQ$ per unit length, so it stays below $P^{0.55}$ with the same exception. This proves \eqref{eq:increment}.

In case (a) we have $\mathsf{gap}(0)\ge a^2P$. Up to the first point where $\mathsf{gap}=\frac12a^2P$, \eqref{eq:increment} gives $\mathsf{gap}\ge a^2P-2P^{0.6}>\frac12a^2P$. So there is no such point, and (a) follows from \eqref{eq:increment}. In case (b) we have $\mathsf{gap}(0)<a^2P$. If $\mathsf{gap}(L)\le a^2P$ there is nothing to prove. Otherwise let $z_1$ be the last point where $\mathsf{gap}=a^2P$. For a pair that attains this minimum, \eqref{eq:increment} gives $\abs{E_j(L)-E_k(L)}\le a^2P+2P^{0.6}\le2a^2P$.
\end{proof}

\paragraph{Typical inputs.} Let $L'=(1-\ee^{-\bar\alpha L})/\bar\alpha$, or $L'=L$ if $\bar\alpha=0$, and let $\bar\eta'$ be the number \eqref{eq:eta} with $L'$ in place of $L$. We claim that
\begin{equation}\label{eq:bulkloss}
\sup_{x\in\cB_P}\Big|h(Y|X=x)-\sum_k\log\big(\ee^{-\bar\alpha L/2}\abs{x_k}\big)-n\bar\eta'\Big|\longrightarrow0 .
\end{equation}
The proof is that of \cref{lem:bulk}, applied to $\hat q$, with the following changes.

\emph{Step 1.} \Cref{lem:lossenergy}(a) replaces \cref{lem:energy}. The proof of \cref{lem:osc} does not use that $A$ is Hermitian, and it also works for $\omega=\gamma_z\ell(E)$, because $1/\gamma_z$ is a smooth function of $z$. Let $U_k=\ee^{-\ii A'_{kk}z}$, $\Theta_k=\int_0^z\gamma_{z'}E_k$ and $\tilde q_k=\ee^{-\ii\Theta_k}U_k\hat q_k$. As in \eqref{eq:disp}, $\tilde q_k(z)=x_k+\mathsf M_k(z)+\tilde O(P^{-1/2})$ with $\mathsf M_k(z)=\int_0^z\sigma_{z'}\,\dd\tilde W_k$. In the expansion of $\int_0^zJ_{kj}$ the derivative of $1/\gamma_z$ gives the new term $-2\bar\alpha\re\int_0^zs_{kj}/\omega$, which oscillates and is $\tilde O(P^{-1})$. Two contributions that do not oscillate no longer vanish. They come from $\ii\hat q_k^\dagger A_{kj}A_{jk}\hat q_k$ in $\mathsf u_{kj}$ and from the product $s_{kj}s_{jk}$. With $\Upsilon_k=\sum_{j\ne k}2\re s_{kj}/(\gamma_z(E_j-E_k))$ we get
\[
\sum_{j\ne k}\int_0^zJ_{kj}=\Upsilon_k(z)-\Upsilon_k(0)+\sum_{j\ne k}\int_0^z\frac2{\gamma_{z'}}\bigg(\frac{\im(\hat q_k^\dagger A_{kj}A_{jk}\hat q_k)}{E_j-E_k}-\frac{\im(s_{kj}s_{jk})}{(E_j-E_k)^2}\bigg)\dd z'+\tilde O(P^{-1/2}).
\]
The phases $\Theta$ cancel in the integrand. So it is a function of $z$ and $\tilde q$, homogeneous of degree zero in $\tilde q$, and replacing $\tilde q$ by $x$ changes it by $\tilde O(P^{-1/2})$. Hence \eqref{eq:phase} becomes
\[
\Theta_k(L)=\Theta_k^0+\Theta_k^*(x)+\tilde O(P^{-1/2}),\qquad\Theta_k^0=\int_0^L\gamma_z\abs{x_k+\mathsf M_k(z)}^2\,\dd z,
\]
with a function $\Theta_k^*$ of $x$ alone.

\emph{Step 2.} Let $\Sigma_z=\int_0^z\sigma_{z'}^2\,\dd z'$. In place of the sines we use the eigenfunctions $\mathsf S_i$, $i\ge1$, of $-(\mathsf S'/\sigma_z^2)'=\mathsf k\,\gamma_z\mathsf S$ with $\mathsf S(0)=\mathsf S(L)=0$ and $\int_0^L\mathsf S'^2\sigma_z^{-2}\,\dd z=1$. They are orthogonal with respect to $\gamma_z\,\dd z$, and they form an orthonormal basis of the Cameron--Martin space of the Gaussian bridge $\mathsf M_k(z)-\frac{\Sigma_z}{\Sigma_L}\mathsf M_k(L)$. So this bridge is $\sum_i\mathsf z_i\mathsf S_i(z)$ with independent standard complex Gaussian vectors $\mathsf z_i$, which are also independent of $\mathsf M_k(L)$. Given $\mathsf M_k(L)$, $\Theta_k^0$ is again a constant plus the sum over $i$ of $\mathsf k_i^{-1}\abs{\mathsf z_i}^2+\langle\mathsf h_i,\mathsf z_i\rangle$, now with the eigenvalues $\mathsf k_i>0$ and $\mathsf h_i=2\int_0^L\gamma_z\mathsf S_i(z)\big(x_k+\frac{\Sigma_z}{\Sigma_L}\mathsf M_k(L)\big)\dd z$. The first eigenfunction is positive in $(0,L)$. So $\abs{\mathsf h_1}\ge\abs{x_k}\int_0^L\gamma_z\mathsf S_1\,\dd z$ if $\abs{\mathsf M_k(L)}\le\frac12\abs{x_k}$, and the rest of the step is the same. In $\bar Y_k$ we now have $\bar x_k=\ee^{-\bar\alpha L/2}U_k(L)^{-1}x_k$ and $\mathsf n_k$ with the covariance $\ee^{-\bar\alpha L}\Sigma_LI=\sigma^2L'I$.

\emph{Steps 3 and 4.} These steps concern the law of $Y$. They use \cref{prop:bound} and \eqref{eq:nash}, which hold for every matrix $A$. In Step 3 the bound $\E_x\log\lambda(v_k)\ge\log\abs{x_k}-C$ now follows from \cref{lem:lossenergy}(a), the circles have the radius $\abs{\bar x_k}=\ee^{-\bar\alpha L/2}\abs{x_k}$, and the Gaussians in $\mathcal F(f_2)$ have variance $\sigma^2L'$. In the last display of Step 4, $\abs{x_k}$ and $L$ become $\abs{\bar x_k}$ and $L'$. This proves \eqref{eq:bulkloss}.

\paragraph{Upper bound.} Let $s^2=\ee^{-\bar\alpha L}P/(2N-1)$, and let $G$ be the law in \cref{sec:duality}. By \eqref{eq:bulkloss} and \cref{lem:lossenergy}(a), \eqref{eq:typ} holds for $x\in\cB_P$ with $\ee^{-\bar\alpha L}\norm x^2$ in place of $\norm x^2$ and $\bar\eta'$ in place of $\bar\eta$. Other inputs may lose less energy than the average. For them we use a wider law. Since $\E_x\norm Y^2\le C(1+\norm x^2)$, we can choose a constant $C_1$ such that the law $\bar G$ of \cref{sec:duality} with $\bar s=C_1s$ in place of $s$ satisfies, by \eqref{eq:dualbound},
\begin{equation}\label{eq:wide}
D(P_{Y|X=x}\Vert\bar G)\le n\log Z_s+\frac{\ee^{-\bar\alpha L}\norm x^2}{2s^2}+C\qquad\text{for every }x .
\end{equation}
Define $\bar G_\ell$ from $\bar G$ as $G_\ell$ was defined from $G$, and use the output law
\[
G'=(1-\varepsilon)\,G+\frac\varepsilon2\,\bar G+\frac\varepsilon{2\abs{\mathfrak L}}\sum_{\ell\in\mathfrak L}\bar G_\ell .
\]
Let $x$ be near-degenerate. By \cref{lem:lossenergy}, except with probability $P^{-10}$ there is an $\ell\in\mathfrak L$ with $\abs{\ell(E(Y))}\le Ca^2P$. In case (a) of the lemma it is the form that was small at the input. In case (b) it is some $E_j-E_k$, and the pair may depend on the noise. This does not matter, because the density of $\sum_\ell\bar G_\ell$ with respect to $\bar G$ is at least $\frac1{Ca}\max_\ell\big(1+(\ell(E(y))/(a^2P))^2\big)^{-1}$. So, as before,
\[
D(P_{Y|X=x}\Vert G')\le\log\tfrac1\varepsilon+\log a+C+D(P_{Y|X=x}\Vert\bar G),
\]
which by \eqref{eq:wide} is smaller than the right-hand side of \eqref{eq:typ} for large $P$. For very large inputs, $D(P_{Y|X=x}\Vert G')\le\log\frac2\varepsilon+D(P_{Y|X=x}\Vert\bar G)$. By \eqref{eq:wide} this exceeds the right-hand side of \eqref{eq:typ} by at most $\log\frac1\varepsilon+C$, and such inputs have probability at most $na^2$. Averaging over $X$ gives
\[
\cC(P)\le\log(\kappa_Ns^{2N-1})+\frac{2N-1}2-\bar\eta'+o(1).
\]
This is the bound of part (a) with $\ee^{-\bar\alpha L}P$ and $\sigma^2L'$ in place of $P$ and $\sigma^2L$. The quotient of these two numbers is $\SNR'$.

\paragraph{Lower bound.} Take $X'$ as in part (a), with $s^2=(1-Ca)P/(2N-1)$ as there. Given the noise path, the Jacobian determinant of $X\mapsto Y$ is $\exp(L\divg V)=\ee^{-nN\bar\alpha L}$, because $\divg V=-2\im\operatorname{tr}A=-nN\bar\alpha$. So $h(Y)\ge h(X')-nN\bar\alpha L$, and by \eqref{eq:bulkloss}
\[
I(X';Y)\ge h(X')-\sum_k\E\log\abs{X'_k}-n\Big(N-\frac12\Big)\bar\alpha L-n\bar\eta'-o(1),
\]
which equals $n$ times the upper bound up to $o(1)$. The value depends on $A$ only through $\bar\alpha$, which is \cref{cor:disp}. \qed

\section{Numerical illustration}\label{sec:num}

No proof in this paper uses a computation. \Cref{fig:num} illustrates \cref{thm:main,thm:key} for $n=2$ and $N=1$, and \cref{tab:cases} illustrates \cref{thm:key} for $n=3$ and for $N=2$. In both $\gamma=\sigma=L=1$, and $A$ has zero diagonal. For $n=2$ and $N=1$ we call the real number $A_{12}=A_{21}$ the coupling. We advance the field by a symmetric split-step scheme with exact linear and Kerr steps, and we estimate entropies from fifth-nearest-neighbor distances in polar coordinates, for $N=2$ in the coordinates of the proof of \cref{lem:bulk}. The accompanying Python script \texttt{fiber\_capacity\_numerics.py} reproduces the numbers of this section up to their statistical errors.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{figures/resonance_and_rate.png}
\caption{At high power the conditional entropy of two samples grows like $\sum_k\E\log\abs{Y_k}$ even in resonance, and the rate follows the same law with and without coupling. (a) Two samples in resonance: both start with the same amplitude and a given relative phase. Each point uses $10^5$ noise realizations. The dashed line is the limit $2\bar\eta=5.82$ without coupling. (b) Rate per sample for half-normal amplitudes and uniform phases. Each point uses $256$ inputs with $8000$ noise realizations each, and its standard error is at most $0.02$ bits. The dashed line is the law of \cref{thm:main}.}\label{fig:num}
\end{figure}

Panel (a) is the delicate case for \cref{thm:key}. The difference $h(Y|X=x)-\sum_k\E\log\abs{Y_k}$ depends on the coupling and on the relative phase, from $4.16$ to $6.36$ nats. But from amplitude $30$ to $300$ it does not move by more than $0.02$ nats. This is consistent with a bound that is uniform in the power. Without coupling, where the exact value is known, the estimate is low by about $0.02$ nats.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}cclrrr@{}}
\toprule
$n$ & $N$ & Input $x$, divided by $R$ & $R=10$ & $R=30$ & $R=100$\\
\midrule
$3$ & $1$ & $(1,\ 1,\ 1)$ & $1.19$ & $1.23$ & $1.24$\\
$3$ & $1$ & $(1,\ \ee^{2\pi\ii/3},\ \ee^{4\pi\ii/3})$ & $-1.34$ & $-1.28$ & $-1.27$\\
$3$ & $1$ & $(1,\ 1,\ -1)$ & $-0.49$ & $-0.50$ & $-0.50$\\
$3$ & $1$ & $(\sqrt{1/2},\ 1,\ \sqrt{3/2})$ & $0.20$ & $0.01$ & $0.00$\\\addlinespace
$2$ & $2$ & $x_1=(1,0)$, $x_2=-(1,0)$ & $-1.23$ & $-1.26$ & $-1.27$\\
$2$ & $2$ & $x_1=(1,0)$, $x_2=(1,1)/\sqrt2$ & $1.28$ & $2.17$ & $3.41$\\
$2$ & $2$ & $x_1=(1,0)$, $x_2=-(1,1)/\sqrt2$ & $-0.41$ & $0.31$ & $1.47$\\
\bottomrule
\end{tabular}
\caption{The quantity $h(Y|X=x)-\sum_k\E\log\abs{Y_k}$ minus its value without coupling, in nats, for three samples and for two modes. Each value uses $10^5$ noise realizations, and its standard error is below $0.01$. Without coupling the quantity tends to $n\bar\eta$, which is $8.73$ in the first four rows and $10.11$ in the last three, and our estimates of it are low by $0.03$ to $0.06$.}\label{tab:cases}
\end{table}

\Cref{tab:cases} makes the same test for three samples and for two modes. It lists the difference to the channel without coupling, which we simulate with the same noise. For three samples every two of them are coupled with strength $1$. In the first three rows the energies are equal. In the fourth row they satisfy $E_1+E_3=2E_2$, a resonance of three samples that also occurs in the proof of \cref{lem:bulk}. For two modes the coupling $A_{12}=A_{21}=\diag(\frac32,\frac12)$ depends on the polarization. In the first five rows the value moves by at most $0.02$ nats from amplitude $30$ to $100$, as in panel (a).

In the last two rows the value grows with the amplitude. This is compatible with \cref{thm:key}, which bounds the entropy only from below. It does not affect \cref{thm:main} either. Inputs in resonance lie outside the typical set $\cB_P$, and for them this lower bound is all that the proof of the converse uses about the entropy. In these rows two samples with different polarizations are in resonance. The coupling then turns the polarizations by angles that depend on the noise, so the output spreads over a range proportional to the amplitude. The estimate is biased upwards there. With one fifth of the realizations it is larger by up to $0.20$ nats, while the other rows change by at most $0.05$ nats. But the growth by about $2$ nats from amplitude $10$ to $100$ is much larger than this. The smallest value in the table is $-1.34$ nats, or $-0.45$ nats per sample.

Panel (b) of \cref{fig:num} shows the rate of independent samples with half-normal amplitude and uniform phase, the input that is optimal in the proof of \cref{thm:main}. Without coupling we obtained the rate by numerical integration of the known transition density \cite{Yousefi2011}. Its excess over the law of \cref{thm:main} falls from $0.19$ bits at $20$\,dB to $0.06$ bits at $30$\,dB and $0.02$ bits at $40$\,dB. With coupling we estimated the difference to this rate by simulating both channels with the same noise. From $10$\,dB on, the rates with coupling $1$ and $3$ are within $0.04$ bits of the rate without coupling.

For \cref{thm:main}(b) we took two samples with one mode and the power loss $1.8$ and $0.2$ at the two frequencies, that is $A=F^{-1}\diag(1+0.9\,\ii,\,-1+0.1\,\ii)F$ and $\bar\alpha=1$. For the input $R\,(1,\sqrt{1.5})$ the estimate of $h(Y|X=x)-\sum_k\E\log\abs{Y_k}$ is $5.36$ nats at $R=30$ and $5.34$ nats at $R=100$, and the limit in \eqref{eq:bulkloss} is $2\bar\eta'=5.36$. At $R=100$ the mean output energies agree with $\ee^{-\bar\alpha}\abs{x_k}^2$ up to $0.1\%$. For the input $R\,(1,-1)$ they are $2.1$ times larger than this, at every amplitude from $10$ to $100$. The two samples are in resonance, and their energy stays at the frequency with the small loss. So in resonance the energies do not follow the average loss, and \cref{lem:energy} has no analogue there.

For \cref{thm:robust} we also simulated the dispersion matrix itself, with Gaussian inputs, $\beta_2=T_{\mathrm s}=\gamma=\sigma=L=1$, and blocks of $n=4$, $16$ and $64$ samples. At $P=10^3$ the mean of $\big|\abs{Y_k}-\abs{X_k}\big|$ is $0.66$, $0.67$ and $0.65$ for these block lengths, while noise alone would give $\pi^{-1/2}=0.56$. This is consistent with \cref{lem:gauss}, whose bound does not depend on $n$.

\section{What this settles, and what it does not}\label{sec:discussion}

\paragraph{No saturation in this model.} In the discrete-time, continuous-distance model the capacity grows without bound, with slope exactly $N-\frac12$. For one mode the growth itself follows from the lower bound of \cite{Sefidgaran2021}. A peak in computed rates is a property of the inputs, channel models and receivers used. In a lossless fiber with a fixed block length, the Kerr effect at high power makes the $n$ phases useless, and up to $o(1)$ nothing else.

\paragraph{The order of limits matters.} A much smaller capacity is reported in \cite{Yousefi2016}. Theorem~1 of that paper concerns a discrete-time periodic model with nonzero dispersion and a fixed block length $n$. It states that the capacity per sample is $\frac1{2n}\log P$ up to a bounded term if the loss does not depend on frequency. The fiber is cut there into segments, and it is written in the definition of the model that their number tends to infinity. But we found no statement, in the theorem or in its proofs, on whether this limit or the limit $P\to\infty$ comes first. The first proof works with a unit of three segments while the input grows, and \cite{Sefidgaran2021} reads the result as one for a fixed distance step. With this reading the two results are compatible. Let $\cC^{(M)}(P)$ be the capacity per sample of the split-step model with $M$ steps, where every step consists of a segment with the Kerr effect and the noise and of a linear segment (\cref{app:limit}). Take one mode and a loss that does not depend on frequency, and assume, as in \cite{Yousefi2016}, that the matrix of a linear segment has no zero entry. Then
\begin{equation}\label{eq:limits}
\begin{aligned}
\lim_{P\to\infty}\frac{\cC^{(M)}(P)}{\log P}&=\frac1{2n}&&\text{for fixed }M>2n\text{ (\cite{Yousefi2016}, as read in \cite{Sefidgaran2021}),}\\
\lim_{P\to\infty}\frac{\cC(P)}{\log P}&=\frac12&&\text{(\cref{thm:robust}).}
\end{aligned}
\end{equation}
The second proof in \cite{Yousefi2016} takes more than $2n$ steps, and some condition of this kind is necessary. If $M=1$, the linear segment can be undone at the receiver, and the slope is $\frac12$. If $M=2$, a linear segment lies between two Kerr segments, as in the unit of three segments, but this is not enough in general. For example, let $n=3$ without loss, let $0$ and $\pm\omega_1$ be the frequencies of the grid, and let $\beta_2\omega_1^2L/4=\frac{2\pi}3$. For inputs with $x_3=0$ the energies of the three samples behind the first linear segment are
\[
\tfrac13\big(\abs{x_1}^2+\abs{x_2}^2\big)+\tfrac23\abs{x_1}\abs{x_2}\cos\big(\vartheta+\tfrac{2\pi k}3\big),\qquad k=1,2,3,
\]
up to an error of order $\sqrt P$, with a random phase $\vartheta$. They determine $\abs{x_1}^2+\abs{x_2}^2$ and $\abs{x_1}\abs{x_2}$. So the receiver learns two energies and not only their sum, and $\cC^{(2)}(P)\ge\frac13\log P-C$.

On the other hand, $\cC^{(M)}(P)\to\cC(P)$ as $M\to\infty$ for every fixed $P$ (\cref{prop:limit}). So for $n\ge2$ the limits $M\to\infty$ and $P\to\infty$ cannot be interchanged. If Theorem~1 of \cite{Yousefi2016} were read with $M\to\infty$ first, it would contradict \cref{thm:robust} and already the lower bound of \cite{Sefidgaran2021}.

Two lengths explain the difference. In \eqref{eq:sde} the exchange of energy between two samples of different power averages out over a length of order $1/(\gamma P)$. The noise makes the phases random only over the much longer length $(\gamma^2\sigma^2P)^{-1/3}$. So the phases rotate fast but coherently, and in a lossless fiber with a fixed block length the energy of every sample changes by at most $P^{0.9}$, for every input with $\norm x^2\le P(\log P)^6$ and except with probability $P^{-10}$ (\cref{lem:energy}). A model with $M$ steps follows \eqref{eq:sde} closely if the Kerr phase per step, of order $\gamma PL/M$, is small. This condition is sufficient but not necessary. By \cite{Sefidgaran2021} the lower bound with slope $\frac12$ still holds without loss if $M$ grows like $P^{2/3}$, and then the phase per step grows like $P^{1/3}$. If $M$ is fixed and the power grows, every step becomes longer than the second length. Then the Kerr effect and the noise make all phases random within each step, and after enough steps only the total energy survives. In line with this, \cite{Sefidgaran2021} finds the slope $\frac1{2n}$ for a model in which the matrix of a linear segment does not depend on $M$ and $M$ grows like a power of $P$ with an exponent below $\frac13$.

The lower-bound half of this observation is due to \cite{Sefidgaran2021}. A related effect was found earlier in \cite{Keykhosravi2016} for a split-step channel. In simulations the lower bound of that paper levels off at high power if the number of segments is fixed. A closed-form bound shows that this level grows at least like half the logarithm of the number of segments, and that the capacity of the split-step channel grows without bound if this number grows suitably with the power.

\paragraph{Strong mode coupling helps at high power.} In the Manakov regime all modes of a time sample share one Kerr phase, so only one phase per sample is lost. If $N$ cores or modes do not interact at all, each loses its own phase, and \cref{thm:main} applied to each gives the slope $N/2$ instead of $N-\frac12$.

\paragraph{Range of the law.} Our theorems do not say at which power the limit is reached. The following is a heuristic estimate. The limit needs a large signal-to-noise ratio, $\SNR\gg1$, and a Kerr phase rate that exceeds the largest dispersive phase rate on the grid, $\gamma P\gg\norm A$. It also needs large phase noise, which without dispersion means $\gamma^2\sigma^2L^3P\gg6\pi^2$ \cite[Section~VI]{Yousefi2011}. Let $B=1/T_{\mathrm s}$ be the bandwidth of the grid. With $\gamma=1.27\,\mathrm{W^{-1}km^{-1}}$ and $\abs{\beta_2}=21.7\,\mathrm{ps^2/km}$, $\norm A/\gamma=\abs{\beta_2}(\pi B)^2/(2\gamma)$ is about $0.2$\,W for $B=50$\,GHz and about $2$\,kW for $B=5$\,THz. With ideal distributed amplification the noise power is $\sigma^2L=K_Th\nu\alpha LB$, where $h\nu$ is the photon energy, $\alpha$ is the loss of the fiber and $K_T\approx1.13$. At $193.4$\,THz, with $0.2$\,dB/km, $L=2000$\,km and $B=50$\,GHz, this is about $0.7\,\mu$W, and $\gamma^2\sigma^2L^3P$ is about $4$ for $P=1$\,W. So the powers are far above those in use. The theorem answers the question of principle for this model, and it is not a design rule for today's links.

\paragraph{What remains open.} The following questions are not settled here.
\begin{enumerate}[leftmargin=*,itemsep=2pt]
\item \emph{Continuous time.} The sample spacing is fixed while $P\to\infty$, and $a_0$ grows like the square of the bandwidth of the grid. In a real fiber the spectrum broadens with power, and a receiver of fixed bandwidth loses part of the signal. Without dispersion this effect is analyzed in \cite{Kramer2018}. With dispersion, \cite[Corollary~1]{Yousefi2016} claims that the capacity saturates for models of infinite dimension, including continuous time. The argument bounds the continuous-time capacity by that of the discrete-time model with $n=\infty$, and this bound is finite if the distance step is fixed while the power grows. With continuous distance, no loss and chromatic dispersion, the discrete-time capacity is unbounded, uniformly in the block length (\cref{thm:robust}). So this argument does not apply there, and we regard it as open whether the capacity of a band-limited receiver stays bounded as $P\to\infty$. Our theorems do not decide it.
\item \emph{The constant for long blocks.} \Cref{thm:robust} holds with one constant for every $n$, but this constant is not sharp. The remainder $o(1)$ in \cref{thm:main} may depend on $n$.
\item \emph{Loss.} If the loss depends on frequency, we have no lower bound with one constant for all block lengths. If the modes of a sample have different average loss, we do not know the sharp constant.
\item \emph{Finite power.} The constant in \eqref{eq:ub} is not explicit, so no improvement on $N\log(1+\SNR/N)$ at a stated finite power is claimed.
\item \emph{Lumped amplification.} The proof of the converse uses noise along the whole last segment of fiber. Links with noise only at a few amplifiers need a separate argument.
\end{enumerate}

\appendix
\section{Proof of \texorpdfstring{\cref{prop:decay}}{the decay of the functional}}\label{app:decay}

\subsection{Bookkeeping}

Let $\sB=(D\Psi)^{-1}$. We call a family of matrices $\mathsf H^{(k)}=(\mathsf H^{(k)}_{jl})$, $k\le n$, \emph{summable} if $\abs{\mathsf H^{(k)}_{jl}}\le\sum_i\sG_{ji}\,\sG'_{il}\,\sG''_{ik}$ with summable matrices $\sG,\sG',\sG''$. Sums and transposes of summable families are summable, and so are the products of $\mathsf H^{(k)}$ with summable matrices, from either side. Moreover
\begin{equation}\label{eq:sumfam}
\sum_k\norm{\mathsf H^{(k)}\eta}^2\le C\norm\eta^2\quad\text{for all }\eta,\qquad \sum_{j,l}\abs{\mathsf H^{(k)}_{jl}}\le C,
\end{equation}
and $\sum_j\abs{\mathsf H^{(k)}_{jl}}$ and $\sum_l\abs{\mathsf H^{(k)}_{jl}}$ are summable matrices in $(l,k)$ and $(j,k)$. If $\mathsf H$ and $\mathsf H'$ are summable families, then $\sum_{j,l}\abs{\mathsf H^{(k)}_{jl}}\abs{\mathsf H'^{(m)}_{lj}}$ is a summable matrix in $(k,m)$. For the first bound in \eqref{eq:sumfam} note that $\mathsf H^{(k)}\eta$ is bounded by $\sG\diag(\sG''_{\cdot k})\sG'\abs\eta$ and that $\sum_k(\sG''_{ik})^2\le C$.

The derivative $D_{v_k}D_{v_l}\xi_{ji}$ vanishes unless $k$ and $l$ both belong to $\{j,i\}$. So \eqref{eq:pair} shows that $\lambda_kD_{v_k}D\Psi$ is a summable family, and hence so is $\lambda_kD_{v_k}\sB=-\sB(\lambda_kD_{v_k}D\Psi)\sB$. In the same way, the sums over $j,l$ of $\lambda_k\abs{D_{v_k}D_{v_m}D_{v_l}\xi_j}$ form a summable matrix in $(k,m)$.

\subsection{Bounds for the fields}

For functions $f$ of $q$ let $\Delta_\mu f=\ee^\varsigma\nabla\cdot(\ee^{-\varsigma}\nabla f)$, and for vector fields let $\divg_\mu U=\ee^\varsigma\nabla\cdot(\ee^{-\varsigma}U)$. Let
\[
\tilde b=V+\kappa\nabla_q\varsigma,\qquad c_0=\divg_\mu\tilde b=\nabla\cdot V-\langle V,\nabla\varsigma\rangle+\kappa\big(\Delta\varsigma-\norm{\nabla\varsigma}^2\big).
\]
For a field $\hat Z$ let $S^Z$ be its derivative matrix $D_q\hat Z$ plus the transpose. Put $\lambda_Z=1$ for $Z\in\cZ_k$ and $\lambda_{T_k}=\lambda_k$.

\begin{lemma}\label{lem:fields}
For $Z\in\cZ_k\cup\{T_k\}$ and every function $f$:
\begin{enumerate}[label=(\roman*),itemsep=1pt]
\item $\abs{\hat Zf}\le C\lambda_Z(\sG\abs{\nabla f})_k$, where $\abs{\nabla f}$ is the vector with entries $\abs{\nabla_{q_j}f}$;
\item $S^Z$ is a summable family in the index $k$ of the sample, and $\abs{\nabla_{q_j}\divg_\mu\hat Z}\le\sG_{kj}$;
\item $[\hat Z,\tilde b]=\mathbf 1_{\{Z=\mathsf X_k\}}\,\omega_k\hat T_k+\hat Z^\sharp$ with $\abs{\hat Z^\sharp f}\le C\lambda_Z(\sG\abs{\nabla f})_k$;
\item $\abs{c_0}\le Cn$ and $\abs{\hat Zc_0}\le C\lambda_Z$;
\item if $w$ is one of $\alpha_k,\beta_k,\delta_k$, then $\norm{\nabla_qw}+\abs{\Delta_\mu w}+\abs{\langle\tilde b,\nabla_qw\rangle}\le Cw$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $\zeta$ be the coefficient of $Z$. Then $\abs\zeta\le C\lambda_Z$, and the $i$-th derivatives of $\zeta$ are at most $C\lambda_Z\lambda_k^{-i}$.

(i) $(\hat Zf)\circ\Psi=\langle\zeta,\nabla_{v_k}(f\circ\Psi)\rangle$ and $\nabla_v(f\circ\Psi)=(D\Psi)^\top(\nabla_qf)\circ\Psi$. Use \cref{lem:shift}(a).

(ii) The coefficient of $\hat Z$ in the direction $q_j$ is $\mathbf 1_{\{j=k\}}\zeta+D_{v_k}\xi_j[\zeta]$. Its derivative in $v$, multiplied by $\sB$, is $D_q\hat Z$. The first part gives $\mathbf 1_{\{j=k\}}D\zeta\,\sB_{kl}$ with $\abs{D\zeta}\le C$, and the second part is summable because $\abs\zeta\le C\lambda_k$ and $\abs{D\zeta}\le C$. Next, $\divg_\mu\hat Z$ is the trace of $D_q\hat Z$ minus $Z\log\lambda_k$. We bound its derivative in $v_m$ by a summable matrix in $(k,m)$. If the derivative falls on $\sB$, we use the last statement on families above. If it produces a third derivative $D_{v_m}D_{v_l}D_{v_k}\xi_j[\zeta]$, we use the remark on third derivatives. The remaining terms either contain $D_{v_m}D_{v_k}\xi_j$ with a bounded factor, and then \eqref{eq:pair} suffices, or they vanish unless $m=k$ and are bounded.

(iii) In the variables $v$, $\tilde b$ becomes $\cK+\tilde e$ with $\tilde e=e+\kappa\,\sB\sB^\top\nabla_v\varsigma$. Since $\nabla_{v_k}\varsigma=v_k/\lambda_k^2$ is bounded together with its derivatives, $\abs{\tilde e_k}\le C\lambda_k$ and $\abs{D_{v_j}\tilde e_k}\le\sG_{kj}$, as for $e$. The commutator with $\cK$ is given by \eqref{eq:comm}. The commutator of $Z$ with $\tilde e$ has the coefficients $Z\tilde e_j-\mathbf 1_{\{j=k\}}D\zeta[\tilde e_k]$, which are at most $C\lambda_Z(\sG_{jk}+\mathbf 1_{\{j=k\}})$.

(iv) $\nabla\cdot V$ is a constant of size at most $Cn$. In the variables $v$, $\langle V,\nabla\varsigma\rangle=\sum_j\langle e_j,v_j\rangle/\lambda_j^2$, because the Kerr part of $b_j$ is orthogonal to $v_j$. This is a sum of $n$ bounded terms, and the derivative of the $j$-th term in $v_k$ is at most $\sG_{jk}$. The same is true for $\norm{\nabla\varsigma}^2=\norm{\sB^\top\nabla_v\varsigma}^2$ and for
\[
\Delta\varsigma=\operatorname{tr}\Big(\sB\sB^\top\Big[D_v^2\varsigma-\sum_j\big\langle\nabla_{q_j}\varsigma,D_v^2\Psi_j\big\rangle\Big]\Big),
\]
by the bounds for $\sB$ and for the derivatives of $\xi$. So $\abs{D_{v_k}(c_0\circ\Psi)}\le C$.

(v) $w$ is a function of $\abs{v_k}$ whose $i$-th derivatives, $i\le2$, are at most $Cw\lambda_k^{-i}$. So $\langle\tilde b,\nabla_qw\rangle=\langle\tilde e_k,\nabla_{v_k}w\rangle$ is at most $Cw$. The other bounds follow from \cref{lem:shift}(a) and \eqref{eq:sumfam}.
\end{proof}

\subsection{Differentiating the functional}

With $F=\ee^g$ the Fokker--Planck equation reads $\partial_zF=\kappa\Delta_\mu F-\divg_\mu(F\tilde b)$. Hence
\begin{equation}\label{eq:dH}
\frac{\dd}{\dd z}\E g=-\kappa\,\cI-\E c_0\le-\kappa\,\cI+Cn .
\end{equation}
For two vector fields and a weight $w$, integrations by parts and the identity $\hat Z\divg_\mu U=\divg_\mu[\hat Z,U]+\langle U,\nabla\divg_\mu\hat Z\rangle$ give
\begin{equation}\label{eq:master}
\begin{aligned}
\frac{\dd}{\dd z}\E\big[w\,\hat Zg\,\hat Z'g\big]={}&-2\kappa\,\E\big[w\langle\nabla\hat Zg,\nabla\hat Z'g\rangle\big]+\E\big[\big(\partial_zw+\kappa\Delta_\mu w+\langle\tilde b,\nabla w\rangle\big)\hat Zg\,\hat Z'g\big]\\&+\mathrm{II}(Z,Z')+\mathrm{II}(Z',Z),\\
\mathrm{II}(Z,Z')={}&\kappa\,\E\big[w\langle S^Z\nabla g,\nabla\hat Z'g\rangle\big]+\kappa\,\E\big[\big(\langle S^Z\nabla g,\nabla w\rangle+w\langle\nabla g,\nabla\divg_\mu\hat Z\rangle\big)\hat Z'g\big]\\&-\E\big[w\big(\hat Zc_0+[\hat Z,\tilde b]g\big)\hat Z'g\big].
\end{aligned}
\end{equation}
We apply this to all terms of $\cQ$. Let
\[
u_k=(\sG\abs{\nabla g})_k+\max_{Z}\norm{S^Z\nabla g},\qquad \sum_k\E u_k^2\le C\,\cI,\qquad t_k=\tau_k\abs{\hat T_kg},\qquad \sum_k\E t_k^2=\cT,
\]
with the maximum over $Z\in\cZ_k\cup\{T_k\}$. By \cref{lem:fields}(i), $\abs{\hat Zg}\le Cu_k$ for $Z\in\cZ_k$, and $\abs{\hat T_kg}\le C\lambda_ku_k$. Let $\mathcal R=\sum_k\E[\alpha_k\sum_{Z\in\cZ_k}\norm{\nabla\hat Zg}^2+\delta_k\norm{\nabla\hat T_kg}^2]$. The weights satisfy
\begin{equation}\label{eq:wbounds}
\begin{aligned}
\alpha_k\lambda_k&\le\mathsf a\tau_k,&\beta_k\lambda_k&\le\mathsf b\tau_k^2,&\delta_k\lambda_k&\le\mathsf d\tau_k^3,\\
\partial_z\alpha_k&\le\mathsf a,&\partial_z\beta_k&\le2\mathsf b\tau_k,&\partial_z\delta_k&\le3\mathsf d\tau_k^2,
\end{aligned}
\end{equation}
and $\lambda_k\ge1$. \Cref{tab:terms} lists every term of \eqref{eq:master} for the three kinds of summands in $\cQ$. The bounds follow from \cref{lem:fields} and \eqref{eq:wbounds}. In row (i) we use $\alpha_k\omega_k\le2\gamma\mathsf a\tau_k$, $\beta_k\omega_k=2\gamma\mathsf b\tau_k^2(1-\rho^2/\lambda_k^2)$ and $t_k\le C\lambda_ku_k$.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lllll@{}}
\toprule
&& $w=\alpha_k$ & $w=2\beta_k$ & $w=\delta_k$\\
& Term in \eqref{eq:master} & $Z=Z'\in\cZ_k$ & $Z=\mathsf X_k$, $Z'=T_k$ & $Z=Z'=T_k$\\
\midrule
(a) & $-2\kappa w\langle\nabla\hat Zg,\nabla\hat Z'g\rangle$ & $=-2\kappa\alpha_k\mathsf D_Z^2$ & $\le2\kappa\sqrt\epsilon\,(\alpha_k\mathsf D_{\mathsf X}^2+\delta_k\mathsf D_T^2)$ & $=-2\kappa\delta_k\mathsf D_T^2$\\\addlinespace
(b) & $\partial_zw\,\hat Zg\,\hat Z'g$ & $\le C\mathsf a\,u^2$ & $\le C\mathsf b\,ut$ & $\le3\mathsf d\,t^2$\\\addlinespace
(c) & $(\kappa\Delta_\mu w+\langle\tilde b,\nabla w\rangle)\,\hat Zg\,\hat Z'g$ & $\le C\mathsf a\,u^2$ & $\le C\mathsf b\,ut$ & $\le C\mathsf d\,t^2$\\\addlinespace
(d) & $\kappa w\langle S^Z\nabla g,\nabla\hat Z'g\rangle$ & $\le C\alpha_ku\,\mathsf D_Z$ & $\le C\beta_ku\,(\mathsf D_{\mathsf X}+\mathsf D_T)$ & $\le C\delta_ku\,\mathsf D_T$\\\addlinespace
(e) & $\kappa\langle S^Z\nabla g,\nabla w\rangle\,\hat Z'g$ & $\le C\mathsf a\,u^2$ & $\le C\mathsf b\,(ut+u^2)$ & $\le C\mathsf d\,ut$\\\addlinespace
(f) & $\kappa w\langle\nabla g,\nabla\divg_\mu\hat Z\rangle\,\hat Z'g$ & $\le C\mathsf a\,u^2$ & $\le C\mathsf b\,(ut+u^2)$ & $\le C\mathsf d\,ut$\\\addlinespace
(g) & $-w\,\hat Zc_0\,\hat Z'g$ & $\le C\mathsf a\,u$ & $\le C\mathsf b\,(u+t)$ & $\le C\mathsf d\,t$\\\addlinespace
(h) & $-w\,\hat Z^\sharp g\,\hat Z'g$ & $\le C\mathsf a\,u^2$ & $\le C\mathsf b\,(ut+u^2)$ & $\le C\mathsf d\,ut$\\\addlinespace
(i) & $-w\,\omega_k\hat T_kg\,\hat Z'g$, only for $Z=\mathsf X_k$ & $\le C\mathsf a\,ut$ & $\le-4\gamma\mathsf b\,t^2+C\mathsf b\,u^2$ & none\\
\bottomrule
\end{tabular}
\caption{All terms of \eqref{eq:master} under the expectation, with $u=u_k$, $t=t_k$, $\mathsf D_Z=\norm{\nabla\hat Zg}$, $\mathsf D_{\mathsf X}=\norm{\nabla\hat{\mathsf X}_kg}$ and $\mathsf D_T=\norm{\nabla\hat T_kg}$. Rows (d) to (i) stand for $\mathrm{II}(Z,Z')$ and $\mathrm{II}(Z',Z)$ together. The constants $C$ depend neither on $\epsilon$ nor on $n$, $z$ or the input.}\label{tab:terms}
\end{table}

\emph{Good terms.} These are $-\kappa\,\cI$ from \eqref{eq:dH}, the entries of row (a) for $\alpha_k$ and $\delta_k$, which add up to $-2\kappa\mathcal R$, and $-4\gamma\mathsf b\,t_k^2$ in row (i), which adds up to $-4\gamma\mathsf b\,\cT$.

\emph{All other terms} are absorbed. Since $\mathsf a^2/(\sqrt\epsilon\,\mathsf b)=\sqrt\epsilon$ and $\beta_k=\sqrt\epsilon\,(\alpha_k\delta_k)^{1/2}$,
\[
\begin{aligned}
\mathsf a\,u_kt_k&\le\sqrt\epsilon\,\mathsf b\,t_k^2+\sqrt\epsilon\,u_k^2,&
\alpha_ku_k\mathsf D_Z&\le\sqrt\epsilon\,\alpha_k\mathsf D_Z^2+\epsilon^{-1/2}\mathsf a\,u_k^2,\\
\mathsf b\,u_kt_k&\le\sqrt\epsilon\,\mathsf b\,t_k^2+\epsilon^{-1/2}\mathsf b\,u_k^2,&
\delta_ku_k\mathsf D_T&\le\sqrt\epsilon\,\delta_k\mathsf D_T^2+\epsilon^{-1/2}\mathsf d\,u_k^2,\\
\mathsf b\,t_k&\le\sqrt\epsilon\,\mathsf b\,t_k^2+\epsilon^{-1/2}\mathsf b,&
\beta_ku_k(\mathsf D_{\mathsf X}+\mathsf D_T)&\le\sqrt\epsilon\,\big(\alpha_k\mathsf D_{\mathsf X}^2+\delta_k\mathsf D_T^2+(\alpha_k+\delta_k)u_k^2\big).
\end{aligned}
\]
The terms with $\mathsf d=\epsilon\,\mathsf b$ are smaller than the same terms with $\mathsf b$, and $u_k\le1+u_k^2$. The numbers $\mathsf a$, $\epsilon^{-1/2}\mathsf a$, $\epsilon^{-1/2}\mathsf b$, $\epsilon^{-1/2}\mathsf d$ and $\mathsf d/\mathsf b$ are at most $\sqrt\epsilon$. So the sum of all these terms over $k$ is at most
\[
C\sqrt\epsilon\,\big(\cI+\mathsf b\,\cT+\mathcal R\big)+C_\epsilon n,
\]
with $C$ independent of $\epsilon$ and $n$. For $\epsilon$ small this is absorbed by half of the good terms, which proves \eqref{eq:decay}. \qed

\section{Proof of \texorpdfstring{\cref{lem:lsi}}{the logarithmic Sobolev inequality}}\label{app:lsi}

\paragraph{Reduction to one sample.} Let $R_kf=\langle\ii q_k,\nabla_{q_k}f\rangle$, and let $g_0$ be the log-density of $q(z)$ with respect to the product measure $\prod_k\lambda(q_k)^{-1}\dd q_k$. Since $\abs{q_k-v_k}\le1$, the quotient $\lambda(q_k)/\lambda(v_k)$ lies in $[\frac12,2]$, so $\abs{g-g_0}\le Cn$, and replacing $\lambda(v_k)$ by $\lambda(q_k)$ changes $\tau_k$ by at most a factor of $2$. The vector $\xi_{jk}$ rotates with $v_k$, and $\xi_k$ depends on $v_k$ only through $\abs{v_k}$. So
\begin{equation}\label{eq:TR}
\hat T_kf-R_kf=\sum_{j\neq k}\langle\ii\xi_{jk},\nabla_{q_j}f\rangle-\langle\ii\xi_k,\nabla_{q_k}f\rangle,\qquad\abs{\hat T_kf-R_kf}\le(\sG\abs{\nabla f})_k .
\end{equation}
For $f=\varsigma$ this gives $\abs{R_k\varsigma}\le C$, because $\hat T_k\varsigma=0$. Hence $\abs{\nabla_{q_k}(g-g_0)}$ and $\abs{R_k(g-g_0)}$ are at most $C$, and
\[
\sum_k\E\big(\abs{\nabla_{q_k}g_0}^2+\tau_k^2\abs{R_kg_0}^2\big)\le C(\cI+\cT+n) .
\]
So it suffices to prove the lemma for $g_0$ and $R_k$. By the chain rule, $\E g_0$ is the sum over $k$ of the mean relative entropies of $q_k$ given $q_1,\dots,q_{k-1}$. The derivatives of these conditional log-densities are conditional expectations of the derivatives of $g_0$. By Jensen's inequality the claim follows from the case of one sample. It reads, for $u$ on $\C^N$ with $\int u^2\,\dd\mathfrak m=1$, $\dd\mathfrak m=\lambda(y)^{-1}\dd y$, $Ru=\langle\ii y,\nabla u\rangle$ and $\tau=\lambda(y)z/(1+\lambda(y)z)$,
\begin{equation}\label{eq:lsi1}
\int u^2\log u^2\,\dd\mathfrak m\le t\int\big(\abs{\nabla u}^2+\tau^2\abs{Ru}^2\big)\dd\mathfrak m+C\log\frac C{tz} .
\end{equation}

\paragraph{Near one circle.} Let $\abs{y_0}\ge4$, and let $\mathcal O$ be the set of points $\ee^{\ii\vartheta}(y_0+y')$ with $y'\perp\ii y_0$ and $\abs{y'}<1$. In the coordinates $(\vartheta,y')\in\T\times\R^{2N-1}$ we have $R=\partial_\vartheta$, $\abs{\partial_{y'}u}\le\abs{\nabla u}$, and $\dd\mathfrak m=\varpi\,\dd\vartheta\,\dd y'$ where $\varpi$, $1/\varpi$ and the derivatives of $\varpi$ are bounded. Also $\abs{\nabla u}\ge\abs{Ru}/\abs y$, and $\abs y^{-2}+\tau^2\ge cz$: if $\lambda z\le1$ then $\tau\ge\lambda z/2$ and $\lambda^{-2}+\lambda^2z^2/4\ge z$, and otherwise $\tau\ge\frac12$. So
\[
\abs{\nabla u}^2+\tau^2\abs{Ru}^2\ge c\big(\abs{\partial_{y'}u}^2+z\abs{\partial_\vartheta u}^2\big).
\]
We use the logarithmic Sobolev inequality on $\T\times\R^{2N-1}$ in the following form. For $0<s,t\le1$ and $\int f^2\,\dd\vartheta\,\dd y'=1$,
\begin{equation}\label{eq:lsicyl}
\int f^2\log f^2\,\dd\vartheta\,\dd y'\le t\int\abs{\partial_{y'}f}^2\,\dd\vartheta\,\dd y'+s\int\abs{\partial_\vartheta f}^2\,\dd\vartheta\,\dd y'+C\log\frac Ct+\frac12\log\frac Cs .
\end{equation}
On $\R^{2N}$ in place of $\T\times\R^{2N-1}$ this is the classical Euclidean inequality \cite{Bakry2014}, with each variable scaled separately. On the cylinder it follows by cutting the circle $\T$ into two overlapping arcs with a smooth partition of unity. Now let $u$ be supported in $\mathcal O$. We apply \eqref{eq:lsicyl} to $f=u\sqrt\varpi$, with $ct$ in place of $t$ and $s=ctz$. Passing from $u$ to $f$ changes the left-hand side by at most $C$ and the right-hand side by at most a constant factor in front of the integrals and a bounded term. This gives \eqref{eq:lsi1}. For $u$ supported in $\{\abs y<6\}$ it follows in the same way from the Euclidean inequality on $\R^{2N}$.

\paragraph{Gluing.} Take a maximal family of circles $\{\ee^{\ii\vartheta}y_i\}$ with $\abs{y_i}\ge4$ and mutual distance at least $\frac12$. By maximality every $y$ with $\abs y\ge4$ is at distance less than $\frac12$ from one of these circles, so the corresponding sets $\mathcal O_i$ and $\{\abs y<6\}$ cover $\C^N$. Comparing volumes, one sees that no point lies in more than $C$ of them. So there is a partition of unity $\sum_i\chi_i^2=1$ subordinate to them, with bounded gradients and with $\chi_i$ invariant under $y\mapsto\ee^{\ii\vartheta}y$. Then $R\chi_i=0$ and $\sum_i\abs{\nabla(\chi_iu)}^2=\abs{\nabla u}^2+u^2\sum_i\abs{\nabla\chi_i}^2$. Moreover
\[
\int u^2\log u^2\,\dd\mathfrak m\le\sum_i\int(\chi_iu)^2\log(\chi_iu)^2\,\dd\mathfrak m+C .
\]
Apply \eqref{eq:lsi1} to each $\chi_iu$ after normalization, and add. The terms $\norm{\chi_iu}^2\log\norm{\chi_iu}^2$ are not positive, because $\sum_i\norm{\chi_iu}^2=1$. This proves \eqref{eq:lsi1} in general. \qed

\section{Regularity and general initial laws}\label{app:reg}

This appendix justifies the computations of \cref{sec:functional} and of \cref{app:decay,app:lsi}. Here the constants $C$ may depend on everything except $z$ and $q$, also on $n$ and on the initial law. With one exception they only show that the integrals exist, and they do not enter our bounds. The exception is the constant in \eqref{eq:nash}. It does not depend on the initial law, and it is used in \cref{sec:sharp} and \cref{app:limit}, where $n$ is fixed. We use the following standard facts on parabolic equations with smooth coefficients: interior $L^p$ and Schauder estimates, the local maximum principle and the Harnack inequality \cite[Chapters~IV and~VII]{Lieberman1996}. Put $d=2nN$ and $v_0=\divg V$. The Fokker--Planck equation of \eqref{eq:sde} is
\begin{equation}\label{eq:fp}
\partial_zp=\kappa\Delta p-\langle V,\nabla p\rangle-v_0\,p .
\end{equation}
Here $V$ is a polynomial of degree three, $\abs{\langle q,V(q)\rangle}\le a_0\norm q^2$, and $v_0$ is a constant with $\abs{v_0}\le2Na_0n$.

\begin{lemma}[Comparison]\label{lem:compare}
Let $w$ be continuous on $[0,z_1]\times\R^d$ and bounded from below, with continuous derivatives $\partial_zw$, $\nabla w$ and $D^2w$ for $z>0$. If $\partial_zw\ge\kappa\Delta w-\langle V,\nabla w\rangle-v_0w$ for $z>0$ and $w(0,\cdot)\ge0$, then $w\ge0$.
\end{lemma}
\begin{proof}
Let $K>2\kappa d+2a_0+\abs{v_0}$ and $\mathsf y(z,q)=\ee^{Kz}(1+\norm q^2)$. Since $\Delta\norm q^2=2d$ and $\abs{\langle V,\nabla\norm q^2\rangle}\le2a_0\norm q^2$,
\[
\kappa\Delta\mathsf y-\langle V,\nabla\mathsf y\rangle-v_0\,\mathsf y\le(2\kappa d+2a_0+\abs{v_0})\,\mathsf y<\partial_z\mathsf y .
\]
Let $\epsilon>0$. The function $w+\epsilon\mathsf y$ is positive at $z=0$ and outside a large ball. If it had a zero, then at a zero with the smallest $z$ its gradient would vanish, its Laplacian would be non-negative, and its derivative in $z$ would be at most zero. This contradicts the strict inequality. So $w+\epsilon\mathsf y>0$, and we let $\epsilon\to0$.
\end{proof}

\paragraph{Gaussian barriers.} Let the law of $q(0)$ be nice, with the constants $c_1,c_2,s_0$ of \cref{sec:functional}. Let $p_\pm(z,q)=C_\pm(z)\,\ee^{-\norm q^2/(2s_\pm(z))}$ with
\[
s_\pm'=2\kappa\pm2a_0s_\pm,\quad s_\pm(0)=s_0,\qquad C_\pm'=-\Big(\frac{\kappa d}{s_\pm}+v_0\Big)C_\pm,\quad C_+(0)=c_2,\quad C_-(0)=c_1 .
\]
A direct computation gives
\[
\partial_zp_\pm-\kappa\Delta p_\pm+\langle V,\nabla p_\pm\rangle+v_0p_\pm=\frac{\pm a_0\norm q^2-\langle q,V\rangle}{s_\pm}\,p_\pm .
\]
So $p_+$ is a supersolution and $p_-$ is a subsolution of \eqref{eq:fp}.

Let $p_R$ solve \eqref{eq:fp} in the ball $\norm q<R$ with zero boundary values and initial value $\chi_Rp_0$, where the smooth cut-off $\chi_R$ equals $1$ for $\norm q\le R/2$, vanishes near the boundary and increases with $R$. By the maximum principle in the ball, $0\le p_R\le p_+$, and $p_R$ increases with $R$. The estimates of the next paragraph also apply to $p_R$ for $\norm q\le R/2-1$, where $\chi_R=1$ on the cylinder used there, because they need only $0\le p_R\le p_+$. They do not depend on $R$, and by \eqref{eq:fp} they also bound the derivatives in $z$. So $p_R$ and its derivatives in $q$ converge locally uniformly on $[0,L]\times\R^d$. The limit $p$ solves \eqref{eq:fp}, and $p(0,\cdot)=p_0$. The function $p_R(z,\cdot)$ is the density of the solution of \eqref{eq:sde} that starts from $\chi_Rp_0$ and is removed when it leaves the ball. The drift of $\norm q^2$ is at most $2a_0\norm q^2+nN\sigma^2$, so the solution does not explode, and $p(z,\cdot)$ is the density of $q(z)$. \Cref{lem:compare} for $p-p_-$ gives
\begin{equation}\label{eq:barriers}
0<p_-(z,q)\le p(z,q)\le p_+(z,q) .
\end{equation}
Moreover $(\log(s_+/s_-))'=2\kappa(1/s_+-1/s_-)+4a_0\le4a_0$. So $s_+/s_-\le\ee^{4a_0z_0}\le\ee^{1/5}<\frac43$ for $z\le z_0$.

\paragraph{Derivatives.} For every multi-index $\alpha$ and $0\le z\le L$
\begin{equation}\label{eq:derbound}
\abs{\partial_q^\alpha p(z,q)}\le C(1+\norm q)^C\,\ee^{-\norm q^2/(2s_+(z))} .
\end{equation}
To see this, fix $(z,q)$, let $r=(1+\norm q)^{-3}$, and use the variables $y$ and $\mathsf t$ in the cylinder of the points $(z-r^2\mathsf t,q+ry)$ with $\norm y\le1$ and $0\le\mathsf t\le1$. In these variables \eqref{eq:fp} has the drift $rV$ and the zero-order coefficient $r^2v_0$. Both are bounded by $C$ together with their derivatives. The cylinder may contain points with a negative first coordinate. So we consider the function $\hat p$ that equals $p-p_0$ for $z>0$ and $0$ for $z\le0$. For $z\ne0$ it solves \eqref{eq:fp} with an additional source, which is $\kappa\Delta p_0-\langle V,\nabla p_0\rangle-v_0p_0$ for $z>0$ and $0$ for $z<0$. Since $\hat p$ is continuous across $z=0$, it is a weak solution in the whole cylinder. The source is discontinuous at $z=0$, but it is bounded and smooth in $q$. The interior $L^p$ estimates therefore bound the first derivatives of $\hat p$ in $y$ on a smaller cylinder by $C$ times the supremum of $\abs{\hat p}$ and of the source on the cylinder. Differentiating the equation in $y$, we obtain by induction the same for the higher derivatives, with finitely many derivatives of $p_0$ on the right-hand side. The constants do not depend on $z$, because the cylinder always has height one. By \eqref{eq:barriers}, and because $s_+$ increases with $z$ and $r\norm q\le1$, these suprema are at most $C(1+\norm q)^C\ee^{-\norm q^2/(2s_+(z))}$. Returning to the old variables costs powers of $1/r$.

\paragraph{The integrals.} Let $g=\log p+\varsigma$ as in \cref{sec:functional}. The derivatives of $\varsigma$ of order one to three are bounded, by \eqref{eq:pair} and \cref{lem:shift}(a). After derivatives in $z$ have been removed with \eqref{eq:fp}, every integrand in \cref{app:decay}, and every $z$-derivative of an integrand of $\Phi$, is $p$ times a product of derivatives of $g$ of total order at most four, times factors that grow at most polynomially. Here $\log p$ counts as such a factor, because $\abs{\log p}\le C(1+\norm q^2)$ by \eqref{eq:barriers}. So the integrand is a finite sum of terms
\[
\text{(polynomial growth)}\cdot\frac{\partial^{\alpha_1}p\cdots\partial^{\alpha_m}p}{p^{m-1}},\qquad1\le m\le4 .
\]
By \eqref{eq:barriers} and \eqref{eq:derbound} such a term is at most
\[
C(1+\norm q)^C\exp\Big(-\frac12\Big(\frac m{s_+}-\frac{m-1}{s_-}\Big)\norm q^2\Big),
\]
and $\frac m{s_+}>\frac{m-1}{s_-}$ because $\frac{s_+}{s_-}<\frac43\le\frac m{m-1}$ for $2\le m\le4$. These bounds are uniform for $0\le z\le z_0$. So the integrals converge absolutely, $\Phi$ can be differentiated under the integral, and the boundary terms of integrations by parts over large balls tend to zero. In particular $\Phi$ stays bounded as $z\to0$. By the same bounds the marginal densities of $(q_1,\dots,q_k)$ are smooth and positive, and they can be differentiated under the integral. So \eqref{eq:lsi1} applies to the conditional densities in \cref{app:lsi}.

\paragraph{General initial laws.} A law with finite second moment is the weak limit of nice laws with convergent second moments, for example of mixtures of a smooth density with compact support and a centered isotropic Gaussian density with small weight. Let $p^{(i)}$ be the densities of $q(z)$ that belong to such a sequence. Fix $x$. For almost every noise path the solution of \eqref{eq:sde} that starts from $x$ exists up to $z=L$. Then the solutions that start close enough to $x$ exist up to $L$ as well, and they depend continuously on the initial value. So $\E[f(q(z))\,|\,q(0)=x]$ is continuous in $x$ for every bounded continuous $f$, and the laws of $q(z)$ converge weakly. On a compact set in $(0,L]\times\R^d$ the $p^{(i)}$ are at most a constant times their integral over a larger compact set, by the local maximum principle. So they are bounded there, and by Schauder estimates so are their derivatives. Hence $p^{(i)}$ and $\nabla p^{(i)}$ converge locally uniformly for $z>0$, and the limit $p$ is the density of $q(z)$. By the Harnack inequality $p>0$. The second moments of $q(z)$ converge as well. Indeed $\E[\norm{q(z)}^2\,|\,q(0)=x]$ is at most $C(1+\norm x^2)$, and it is continuous in $x$ because the fourth moments are bounded for bounded $x$.

We write $\Phi$ as the sum of $\int p\log p\,\dd q$, $\E\varsigma$ and $\cQ$. The integrand of $\cQ$ is non-negative because $\beta_k^2\le\alpha_k\delta_k$, and $\varsigma\ge0$ because $\lambda\ge1$. Let $p_*$ be a Gaussian density. Then $p\log(p/p_*)-p+p_*\ge0$, and $\int p^{(i)}\log p_*\,\dd q$ converges to $\int p\log p_*\,\dd q$ because $\log p_*$ is a quadratic polynomial. Fatou's lemma, applied to these three integrands, shows that $\Phi(z)$ is at most the lower limit of its values for the nice laws.

\paragraph{A bound in $L^2$.} For nice laws \eqref{eq:fp} gives $\frac{\dd}{\dd z}\int p^2\,\dd q=-2\kappa\int\norm{\nabla p}^2\,\dd q-v_0\int p^2\,\dd q$. With Nash's inequality $\big(\int p^2\big)^{1+2/d}\le C\int\norm{\nabla p}^2\,\big(\int p\big)^{4/d}$ \cite{Bakry2014} and $\int p=1$ it follows that
\begin{equation}\label{eq:nash}
\int p(z,q)^2\,\dd q\le C\big(1+z^{-d/2}\big),\qquad0<z\le L,
\end{equation}
where $C$ does not depend on the initial law. By Fatou's lemma this holds for every initial law with finite second moment.

\section{Continuous distance as the limit of split-step models}\label{app:limit}

Let $M\ge1$ and $\delta=L/M$. In every step of the split-step model with $M$ steps the field first follows \eqref{eq:sde} without the linear part, that is with $A=0$, over the length $\delta$, and then it is multiplied by the matrix $\ee^{\ii A\delta}$. The first part of a step maps $q$ to the field with the samples $(q_k+\sigma\tilde W_k(\delta))\exp\big(\ii\gamma\int_0^\delta\abs{q_k+\sigma\tilde W_k}^2\,\dd z\big)$, where $\tilde W$ is a Brownian motion, because the increments of $W_k$ are only rotated by a phase that depends on the past. So this is the model of \cite{Sefidgaran2021}, in which the noise of a step is added in a number of sub-steps that tends to infinity. The capacity with continuous distance is defined there as the limit of the capacities as the number $M$ of steps tends to infinity. Let $\cC^{(M)}(P)$ be the capacity per sample of this model, defined as in \eqref{eq:cap}.

\begin{proposition}\label{prop:limit}
For every matrix $A$ and every $P>0$, $\cC^{(M)}(P)\to\cC(P)$ as $M\to\infty$.
\end{proposition}
\begin{proof}
In this proof the constants $C$ do not depend on $M$ or on the input, unless we say so, and $\norm{\mu-\nu}_{\mathrm{TV}}=\sup_B\abs{\mu(B)-\nu(B)}$. Let $V^{\mathrm K}(q)=(\ii\gamma\abs{q_k}^2q_k)_{k\le n}$ be the Kerr part of $V$. Let $q^M$ be the field of the split-step model, driven by the same noise as $q$, and let $Y^M$ be its output.

\emph{Uniform bounds.} $V^{\mathrm K}(q)$ is orthogonal to $q$, and a linear step increases the norm at most by the factor $\ee^{a_0\delta}$. So $\E_x\sup_z\norm{q^M(z)}^i\le C_i(1+\norm x^i)$ for every $i\ge1$, and the same holds for $q$. Moreover the densities of $Y$ and $Y^M$ given $X=x$ are bounded in $L^2$ by $C$. For $Y$ this is \eqref{eq:nash}. For $Y^M$ let $\phi=(\int p^2\,\dd q)^{-2/d}$, where $p$ is the density of $q^M(z)$. On a segment with noise the drift is divergence-free. If $p$ is nice at the beginning of the segment, Nash's inequality shows as in \eqref{eq:nash} that $\phi$ grows at least at a constant rate $c>0$. Every density in $L^2$ with finite second moment is the limit in $L^2$ of nice densities with convergent second moments, so by \cref{app:reg} and Fatou's lemma this is true in general. On the first segment, which starts from the point $x$, \eqref{eq:nash} gives $\phi(z)\ge cz$. A linear step multiplies $\phi$ by $\ee^{2v_0\delta/d}$. So $\phi(L)\ge c$.

\emph{The output laws.} For every $R$ we claim that
\begin{equation}\label{eq:tv}
\sup_{\norm x\le R}\big\Vert P_{Y^M|X=x}-P_{Y|X=x}\big\Vert_{\mathrm{TV}}\longrightarrow0\qquad\text{as }M\to\infty .
\end{equation}
Let $\delta'>0$ be small, and let $z_*$ be the largest multiple of $\delta$ with $L-z_*\ge\delta'$. First, $q^M(z_*)-q(z_*)\to0$ in probability, uniformly for $\norm x\le R$. Indeed, as long as both fields stay in a fixed ball, Gronwall's inequality bounds their distance by a constant times $\delta+\sup_{\abs{z-z'}\le\delta}\norm{W(z)-W(z')}$, and they leave a large ball only with small probability.

Next we let \eqref{eq:sde} start at $z_*$ from a point $x_*$ with $\norm{x_*}\le R_1$. Let $\bar q$ be the path from $x_*$ without noise, and let $q^{\mathrm{lin}}$ solve \eqref{eq:sde} on $[z_*,L]$ with $V^{\mathrm K}(\bar q(z))$ in place of $V^{\mathrm K}(q)$. This equation is linear. So $q^{\mathrm{lin}}(L)$ is Gaussian with mean $\bar q(L)$, and its covariance matrix lies between $c\,\delta'I$ and $C\delta'I$. We compare $q^{\mathrm{lin}}$ and $q$ with Girsanov's theorem, first up to the point where they leave a ball, in which the two drifts differ by a bounded vector. Since neither of them explodes, we can let the radius of this ball tend to infinity. With Pinsker's inequality, the laws of $q^{\mathrm{lin}}(L)$ and $q(L)$ differ in total variation by at most
\[
\Big(\frac1{2\sigma^2}\,\E\int_{z_*}^L\norm{V^{\mathrm K}(q^{\mathrm{lin}})-V^{\mathrm K}(\bar q)}^2\,\dd z\Big)^{1/2}\le C_{R_1}\delta',
\]
where $C_{R_1}$ depends on $R_1$ but not on $M$, $\delta'$ or $x_*$. The same is true for the split-step model that starts at $z_*$ from a point $x_*'$, with its own path without noise. There both processes undergo the same invertible linear maps at the ends of the steps, which do not change a relative entropy, and the integral runs over the segments with noise. For fixed $\delta'$ the means and the covariance matrices of the two Gaussian laws approach each other as $M\to\infty$ and $\norm{x_*-x_*'}\to0$, uniformly in the ball. So the upper limit of the left-hand side of \eqref{eq:tv} is at most $2C_{R_1}\delta'$ plus the supremum of $\PP(\norm{q(z)}\ge R_1/2\,|\,X=x)$ over $z\le L$ and $\norm x\le R$. We let $\delta'\to0$ and then $R_1\to\infty$.

\emph{Entropies.} Here $C$ may depend on $R$. Let $f_1,f_2$ be densities on $\R^d$ with $\int f_i^2\le C$ and $\int\norm y^2f_i\le C$, and let $\mathsf D=\abs{f_1-f_2}$. By the Cauchy--Schwarz inequality $\int\mathsf D\log^+\max(f_1,f_2)$ and $\int\mathsf D\,\norm y$ are at most $C\norm{\mathsf D}_{L^1}^{1/2}$. So the argument in Step~4 of the proof of \cref{lem:bulk} shows that $h(f_1)-h(f_2)\to0$ as $\norm{\mathsf D}_{L^1}\to0$, uniformly in $f_1$ and $f_2$. With \eqref{eq:tv} and the uniform bounds it follows that, for every $R$, $I(X;Y^M)-I(X;Y)\to0$ uniformly over all input laws on the ball $\norm x\le R$.

\emph{Capacities.} Let $\E\norm X^2\le nP$, and let $\varepsilon_R=\PP(\norm X>R)\le nP/R^2$. Let $h_{\mathrm b}$ be the binary entropy. The chain rule for the event $\norm X>R$ gives
\[
\begin{aligned}
0\le I(X;Y)-(1-\varepsilon_R)\,I\big(X;Y\,\big|\,\norm X\le R\big)&\le h_{\mathrm b}(\varepsilon_R)+\varepsilon_R\,I\big(X;Y\,\big|\,\norm X>R\big)\\
&\le h_{\mathrm b}(\varepsilon_R)+C\varepsilon_R\log\Big(C+\frac C{\varepsilon_R}\Big).
\end{aligned}
\]
For the last step note that the second moment of $Y$ given $\norm X>R$ is at most $C(1+1/\varepsilon_R)$, which bounds its entropy from above, and that $h(Y|X=x)\ge-C$ by Jensen's inequality and the bound in $L^2$. The same holds for $Y^M$. The right-hand side tends to zero as $R\to\infty$, uniformly in $M$ and in the input law. So $I(X;Y^M)-I(X;Y)\to0$ uniformly over all input laws with $\E\norm X^2\le nP$, and the claim follows.
\end{proof}

\end{document}